\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage{hyperref}

\newcommand*{\PaperAuthors}{Yaozhi Tang}
\newcommand*{\PaperAuthorNames}{Yaozhi Tang}
\newcommand*{\PaperDate}{28 December 2026}
\definecolor{ink}{RGB}{15,66,86}
\definecolor{linkblue}{RGB}{21,80,133}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=linkblue,urlcolor=linkblue,
 pdftitle={Two robust dimension gaps for the heavy-ball method},
 pdfauthor={\PaperAuthorNames}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\B}{\mathcal B}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\cyc}{\mathrm{Cycle}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\fcode}[1]{\texttt{\small #1}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\title{\bfseries Two robust dimension gaps\\for the heavy-ball method}
\author{\PaperAuthors}
\date{\normalsize\PaperDate}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}
  \ifx\PaperAuthors\@empty\else\medskip{\large\@author\par}\fi
  \medskip\@date
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
How many dimensions does Polyak's heavy-ball method need to produce
a nonconvergent trajectory on a strongly convex function with Lipschitz
gradient? The minimum is four throughout one explicit closed parameter
box and six throughout two disjoint closed boxes, all with nonempty
interior. This answers the two cases of the open-set question of Ren
and Zheng. Below each minimum, every initial pair gives geometric
convergence. At the minimum, fixed lists of phase positions give cycles
of least periods 13 and 21, respectively. In dimension four we also
construct a smooth attracting cycle whose basin contains a ball of
starts from rest. For the lower bounds, linear dependence on each
finite window selects an inequality forcing a common energy to decrease.
We give explicit interior points approaching the known period-21
threshold and a separate spectral argument near two thresholds.
Lean verifies the dimension gaps, attraction from rest and the
two neighborhood results, including their single-point hypotheses.
\end{abstract}

\section{Introduction}\label{sec:intro}
How many dimensions does it take for Polyak's heavy-ball method to fail to converge?
We study the iteration \cite{polyak}
\begin{equation}\label{hb}
 x_{k+1}=(1+b)x_k-bx_{k-1}-\alpha\nabla f(x_k),\qquad k\ge0 ,
\end{equation}
on differentiable functions $f:\R^d\to\R$ that are $\mu$-strongly convex with $L$-Lipschitz gradient. We call these functions admissible. The bounds $0<\mu<L$ need not be optimal. The objective, step size $\alpha>0$ and momentum $b$ stay fixed throughout a trajectory. We allow arbitrary initial positions $x_{-1},x_0$ unless we specify a start at rest, $x_{-1}=x_0$. State vectors carry the Euclidean norm.

Write $q=(G,b,m)=(\alpha L,b,\mu/L)$. For $0<b<1$ and $0<G<2(1+b)$ all admissible quadratics give convergence in every dimension. Indeed, each eigenvalue $\lambda\in[\mu,L]$ gives a characteristic polynomial $z^2-(1+b-\alpha\lambda)z+b$ with both roots inside the unit disk. General objectives can exhibit persistent cycles \cite{LRP,GTD}. Ren and Zheng \cite{RZ} found two parameter points where increasing the dimension by one makes a cycle possible. They asked whether each dimension gap persists on an open set. We answer both cases posed in their question~(i), $r=2$ and $r=3$. We rule out all forms of nonconvergence in the lower dimensions throughout explicit neighborhoods.

\subsection{Two dimension gaps}
The boxes in the main theorem are closed balls for the maximum norm in $\R^3$. For the first gap let
\begin{equation}\label{box}
 \begin{aligned}
 q_0&=(G_0,b_0,m_0)=
 \left(\frac{70471}{31800},\frac{6169}{9900},\frac1{100}\right),\\
 \B&=\{q:\norm{q-q_0}_\infty\le\eps\},\qquad \eps=10^{-4}.
 \end{aligned}
\end{equation}
For the second gap put
\[
 G_*=\frac{89631}{40000},\quad b_*=\frac{769}{1250},\quad
 m_c=0.009362812665754,\quad G_c=G_*+10^{-12}.
\]
Use the following three boxes, indexed by their radii in units of $10^{-16}$.
\begin{equation}\label{smallbox}
\begin{aligned}
 j&\in\{1,500,4000\},\qquad r_j=j\,10^{-16},\\
 m_1&=m_{500}=m_c,\qquad m_{4000}=m_c-10^{-12},\\
 \B_{6,j}&=\{q:\norm{q-(G_c,b_*,m_j)}_\infty\le r_j\},\qquad
 \B_6=\bigcup_j\B_{6,j}.
\end{aligned}
\end{equation}
The concentric box $\B_{6,500}$ contains the reference box $\B_{6,1}$. The shift in $m$ puts the larger box $\B_{6,4000}$ outside both. Decimals denote exact rationals unless marked as approximations.

Here the minimum dimension of nonconvergence at $q$ is the least $d$
in which some admissible objective and initial pair yield a
nonconvergent sequence. This definition is independent of $L$,
since rescaling $f$ by $1/L$ and taking the step size $G$ preserves
the recurrence. Any finite limit in \eqref{hb} must be stationary
and hence equal to the unique minimizer.

\begin{theorem}[Minimum dimension of nonconvergence]\label{main}
On each region below, the minimum dimension of nonconvergence is $s+1$. The integer $K$ is the least period of the example attaining this minimum.
\[
\begin{array}{c|ccc|cc}
 \mathrm{Region} & s & s+1 & K
 & \delta_s & C_s\\ \hline
 \B   & 3 & 4 & 13 & 1-1/(4\cdot10^6) & 4\cdot10^6\cdot18\cdot4^{18}\\
 \B_6 & 5 & 6 & 21 & 1-1/(2\cdot10^{12}) & 2\cdot10^6\cdot28\cdot4^{28}
\end{array}
\]
For every $q$ in the indicated region and every $L>0$, set $\mu=mL$ and $\alpha=G/L$.
\begin{enumerate}
\item In every dimension $1\le d\le s$, the iterates for every admissible objective and every initial pair converge to the unique minimizer $x_*$. The squared errors $E_k=\norm{x_k-x_*}^2$ satisfy
\begin{equation}\label{rate}
 E_k\le\delta_s^{\,k+1} C_s(E_{-1}+E_0),\qquad k\ge-1 .
\end{equation}
\item In dimension $s+1$ there exist an admissible objective and an initial pair giving $K$ distinct phases and least period $K$. For each row one can fix the phase positions across the entire region, allowing the objective to depend on the parameters.
\end{enumerate}
\end{theorem}

Sections~\ref{sec:energy}--\ref{sec:cycle} prove the first row. Section~\ref{sec:direct} proves the second row and gives the five-dimensional estimate on a larger box. Let $P_{21}=(G_*,b_*,m_*)$ be the known algebraic threshold defined in Section~\ref{sec:direct}. Theorem~\ref{direct} also proves that every $P_{21}+(h,0,0)$ with $0<h<10^{-12}$ is interior to the region of simultaneous five-dimensional convergence and six-dimensional cycling. The rates in \eqref{rate} are conservative. Their purpose is to exclude even aperiodic failure of convergence.

The dimension bound for each row comes from its own finite certificate.
The first uses 18 successive positions and the second uses 28.
Appendix~\ref{app:transfer} extends the two single-point
configurations of \cite{RZ} to neighborhoods of their algebraic
thresholds. The explicit estimates and cycles in Theorem~\ref{main}
have separate finite proofs.

\begin{corollary}[Open sets of parameters]\label{open}
In the notation of Ren and Zheng \cite{RZ}, write $\Omega_{K,\cyc}^{(d)}$ for the quadratically stable triples $(m,b,G)$ admitting a nonconstant $K$-periodic trajectory with free initial positions in $\R^d$, and put $\Omega_{\cyc}^{(d)}=\bigcup_{K\ge3}\Omega_{K,\cyc}^{(d)}$. Then
\begin{equation}\label{incl}
\begin{aligned}
 \{(m,b,G):(G,b,m)\in\B\}
 &\subseteq \Omega_{13,\cyc}^{(4)}\setminus\Omega_{\cyc}^{(3)},\\
 \{(m,b,G):(G,b,m)\in\B_6\}
 &\subseteq \Omega_{21,\cyc}^{(6)}\setminus\Omega_{\cyc}^{(5)}.
\end{aligned}
\end{equation}
Thus $\Omega_{\cyc}^{(2r)}\setminus\Omega_{\cyc}^{(2r-1)}$ has nonempty interior for both $r=2$ and $r=3$.
\end{corollary}
\begin{proof}
All these triples satisfy $0<b<1$ and $0<G<2(1+b)$. Apply Theorem~\ref{main} with $L=1$ and observe that every convergent periodic sequence is constant. Each box has positive radius, and the coordinate permutation preserves its interior.
\end{proof}

\subsection{Starting from rest}
For $b\ne0$ two successive positions determine their predecessor uniquely. A start at rest therefore cannot land in finitely many steps on a cycle whose successive positions are distinct. An attracting cycle may nevertheless have a basin meeting the diagonal $x_{-1}=x_0$. For the first gap that basin can contain a ball of starts from rest.

\begin{theorem}[Attraction from rest]\label{rest}
There exist $Y_0\in\R^4$ and 13 distinct points
$X_0,\ldots,X_{12}\in\R^4$, independent of $q$ and $L$, with the
following property. For each $q\in\B$ and $L>0$ there is an admissible
$C^\infty$ objective on $\R^4$ with the $X_j$ as a cycle in cyclic
order. Extend $X$ periodically. Every initial pair satisfies
\[
 \max\{\norm{x_{-1}-Y_0},\norm{x_0-Y_0}\}\le10^{-10}
 \quad\Longrightarrow\quad
 \lim_{k\to\infty}\norm{x_k-X_k}=0 .
\]
For each $j$, every initial pair within $10^{-10}$ of
$(X_j,X_{j+1})$ in the maximum of the two Euclidean distances satisfies
$\norm{x_k-X_{j+k+1}}\to0$.
\end{theorem}

Together with the lower bound in Theorem~\ref{main}, Theorem~\ref{rest} gives the minimum dimension four throughout $\B$ even for infinitely differentiable objectives and zero initial momentum. Its proof in Section~\ref{sec:rest} uses exact finite checks and a smoothing argument. The examples in Theorems~\ref{main} and~\ref{rest} may use different objectives.

\subsection{Prior results and scope}\label{scope}
\lead{A spectral threshold and a dimension threshold.}
Pasechnyuk-Vilensky and Tak\'a\v{c} \cite[Theorem 3.17, Table 2 and Appendix G.4]{PV} identified a period-21 plateau at $(G_*,b_*)$. The three frequencies are $\{3,4,5\}/21$. Their lag pairs $(1,-20),(-12,9),(-4,-25)$ reduce to $1,9,17$ modulo 21. Their condition number is $1/m$. The plateau describes a relatively open part of a critical surface on which the optimal frequency support persists.

Ren and Zheng \cite[Theorems 1.1 and 1.2]{RZ} determined sharp
dimension bounds at two algebraic points. At the first point a
four-dimensional 10-cycle exists and dimension three admits no
nonconstant periodic orbit. At the period-21 point they exhibited
a six-dimensional cycle and excluded all nonconstant periodic orbits
in dimension five. Their local exclusion allows the neighborhood to
depend on a prescribed period cutoff. Their Section 5.2 also supplies
the six signed lags used in the period-21 spectral argument of
Appendix~\ref{app:transfer}.

Here a single neighborhood of the period-21 point suffices for
geometric convergence of \emph{all} trajectories in dimensions at
most five. Intersecting this neighborhood with a region of
six-dimensional cycles gives the second inclusion in
Corollary~\ref{open}. The first inclusion uses a different tuning
from their period-10 point. Ren and Zheng also give numerical evidence
for a strictly feasible six-dimensional 32-cycle elsewhere
\cite[discussion of question (i)]{RZ}. Such a construction alone
leaves open the behavior in lower dimensions at the same parameters.

\lead{Why counting frequencies does not suffice.}
A feasible periodic spectrum supported on $r$ nonreal conjugate frequency pairs admits a natural realization on $r$ orthogonal planes \cite[Proposition 5.1]{FHDA}. This yields a dimension upper bound. The cyclic averaging used in \cite[Theorem 6.13]{GTD} may raise the rank of the Gram matrix. The scalar example below illustrates this point. Theorem 5.4 of \cite{PV2} gives open sets at fixed condition number where multiple frequencies are necessary. The minimum ambient dimension still requires a separate argument. Ma's archive \cite{Ma} describes a different critical family with rate
below one in each fixed finite dimension and unit rate without a
dimension bound. In our boxes a finite dimension already admits
a nonconstant periodic orbit. The planar equality in Conjecture 5.2 of Fotopoulos et al.~\cite{FHDA} remains outside the scope of our results.

For example, take $L=\alpha=1$, $\mu=1/7$, $b=19/20$ and repeat
\[
 (x_0,\ldots,x_6)=(11,5,-5,-11,-9,0,9).
\]
The required derivatives satisfy
$20f'(x_i)=39x_i-19x_{i-1}-20x_{i+1}$ with cyclic indexing.
In increasing order of position, the successive slopes of $f'$ are
$3/10$, $9/10$, $61/100$, $19/20$, $9/16$ and $27/40$.
Interpolate $f'$ linearly and extend it with slope $1/2$ at each end.
All secant slopes lie in $[1/7,1]$, so its integral is admissible.

The sequence has zero mean and all three nonzero frequency pairs.
Indeed $X(z)=\sum_{i=0}^6 x_i z^i$ satisfies
\[
 (-4z+z^2+z^3-4z^4)X(z)
 = z-1+(-1+45z+9z^2-36z^3)(z^7-1).
\]
At a nontrivial seventh root of unity the right-hand side is nonzero.
The Gram matrix $(x_i x_j)$ has rank one. Its circular average
$A_{ij}=\tfrac17\sum_{k=0}^6 x_{i+k}x_{j+k}$ has rank six.
The row sums vanish, and the leading six-by-six block is invertible.
The files \fcode{ScalarCycle} and \fcode{ScalarRank} verify the
construction, including an integer inverse of this block.

\lead{The rational point and initialization.}
At $q_0$, Pasechnyuk-Vilensky and Tak\'a\v{c} \cite[Proposition 3.13]{PV} obtained a five-dimensional trajectory approaching a two-frequency cycle from rest. They asked on p.~23 whether a scalar trajectory can fail to converge at this tuning. Theorem~\ref{main} answers this in the negative. The computational study \cite{HA} reports exclusion of scalar cycles up to length 25 at $q_0$, using an earlier numbering of the proposition.

For free initial positions a four-dimensional cycle at $q_0$ already follows from \cite[Proposition E.12]{PV}. The extra coordinate tends to zero. Take limits along residue classes modulo 13 and project the recurrence onto the first four coordinates. Continuity of the gradient and the formula for the gradient of a restriction give a cycle for the restriction to that subspace. The finite inequalities for the two weights in \cite[Appendix F.3]{PV} are strict. Appendix~\ref{app:old} checks that these weights work throughout $\B$. The integer positions in Section~\ref{sec:cycle} give an independent
witness. Both constructions are formalized.

The construction in \cite[Corollary 4.8 and Lemma C.11]{PVD} uses
$2J+1$ dimensions for a start from rest under its $J$-atom hypotheses.
For Polyak's tuning and condition number at least 100, Hernanz
\cite[Theorem D]{Hernanz} constructs a scalar five-cycle containing
a rest state. The repeated position permits exact cycling from rest.
Liu et al.~\cite[Proposition 10]{Liu} give a smooth scalar example
with an interval of rest starts attracted to a three-cycle at
$(G,b)=(400/121,81/121)$. Orvieto \cite[Appendix E]{Orvieto}
constructs an analytic perturbation with an attracting periodic orbit
whose basin contains an equal starting pair. Our question is whether
attraction from rest occurs in the \emph{least} possible dimension
throughout the same box for which the lower bound holds. Theorem~\ref{rest}
gives a single rest point, a uniform perturbation radius and fixed
phase positions for that box.

\lead{Other formal results.}
Related computations include the Lean verification accompanying \cite{FHDA} and the PACE project note \cite{PACE} on a question of Goujaud et al.~\cite{riddles}. The PACE note reports dimension-independent convergence on a disjoint box centered at $(113/50,3/5,1/100)$.

\subsection{Proof strategy}
Smooth convex interpolation \cite{THG} turns samples from one objective into directed inequalities. The resulting quadratic forms in a finite history are related to lifting methods \cite{VL} and computational searches for cycles \cite{GDT}. A certificate valid in all dimensions would contradict the very cycles that give the upper bounds here. To exploit the dimension, form $s+1$ vectors from a window of positions. In dimension at most $s$ these vectors are linearly dependent. A dependence selects one of 32 inequalities on 18 positions for $s=3$, or one of 60 inequalities on 28 positions for $s=5$. Within each family, the selected inequality yields decay of a common energy, even if the selection changes at every step. The first family also limits how closely nonconvergent trajectories can follow affine three-planes in higher dimensions (Proposition~\ref{flat}).

\lead{Data and verification.}
The finite certificates and Lean development form a separate software
companion to this paper. Unless otherwise indicated, paths and
commands below are relative to the \fcode{reference/} directory
of the extracted verification archive. Section~\ref{sec:lean} gives the entry points,
verification commands and the scope of the formal results. The
arithmetic checks and the Lean development share the certificate data.

To see why time consistency matters, replace $\alpha\nabla f$ in one dimension by a freely switching gain from $[Gm,G]$. For $T(a)=\left(\begin{smallmatrix}a&-b\\1&0\end{smallmatrix}\right)$, $a_+=1+b-Gm$ and $a_-=1+b-G$, the characteristic polynomial of $T(a_+)T(a_-)$ at $-1$ equals
\[
 (1-b)^2+a_+a_-=-\frac{88897198775653}{110124036000000}<0
 \qquad(q=q_0).
\]
Thus the alternating product has an eigenvalue below $-1$. We will need inequalities coupling different times on the same objective.

\section{A dimension-dependent decrease test}\label{sec:energy}

\subsection{Directed interpolation inequalities}
Set $\Phi=\alpha f$. A minimizer exists by coercivity and continuity. It is unique by strong convexity and stationary by differentiability. Translate it to zero, subtract a constant so that $\Phi(0)=0$, and keep the symbol $x_k$ for the translated positions. The outer curvature bounds
\[
 \ell_o=(G_0-\eps)(m_0-\eps),\qquad U_o=G_0+\eps
\]
satisfy $\ell_o\le Gm$ and $G\le U_o$. The lower quadratic model for $\Phi$ follows from strong convexity and the upper one by integration along line segments. Thus
\[
 h(x)=\frac{\Phi(x)-\ell_o\norm{x}^2/2}{U_o-\ell_o},\qquad
 A=\nabla h,\qquad B=I-A,\qquad
 p(x)=\ip{x}{A(x)}-h(x)-\tfrac12\norm{A(x)}^2
\]
give a convex $h$ with a unit upper quadratic model. Use subscripts for evaluation at samples $z_i$. The following form of the interpolation inequalities will be convenient.
\begin{align}
 D_{ij}
 &=h_i-h_j-\ip{A_j}{z_i-z_j}-\tfrac12\norm{A_i-A_j}^2 \nonumber\\
 &=p_j-p_i+\ip{B_i}{A_i-A_j}\ge0 .\label{edge}
\end{align}
Indeed, $h-\ip{A_j}{\cdot}$ is minimized at $z_j$. Apply its upper model at $z_i$ with displacement $A_j-A_i$ and compare with its minimum. For the sample $z_0=0$, we have $A_0=B_0=0$ and $p_0=0$, so
\begin{equation}\label{anchor}
 p_i=D_{0i}\ge0,\quad
 \bar p_i:=\ip{B_i}{A_i}-p_i=D_{i0}\ge0,\quad
 p_i+\bar p_i=\tfrac14\norm{z_i}^2-\norm{A_i-z_i/2}^2 .
\end{equation}

\subsection{Windows and a common energy}
For each $k\ge-1$, let $X$ be the matrix with rows $X_i=x_{k+i}$, $0\le i\le17$. Use $z_i=X_i$ for $1\le i\le16$ and $z_0=0$. In particular $X_0$ is a position, whereas vertex zero of the interpolation graph is the minimizer. For the interior rows the recurrence gives
\begin{equation}\label{subst}
 A_i=\frac{(1+b-\ell_o)X_i-bX_{i-1}-X_{i+1}}{U_o-\ell_o},
 \qquad B_i=X_i-A_i .
\end{equation}
Let $Z_k$ comprise rows $0,\ldots,16$ of $X$. Its shift $Z_{k+1}$ comprises rows $1,\ldots,17$. We use
\begin{equation}\label{V}
 V_k=\tr(Z_k^\top PZ_k)+\sum_{i=1}^{15}(u_i\bar p_i+v_i p_i),
 \qquad \eta=\frac1{2000000}.
\end{equation}
The shift in $V_{k+1}$ also shifts the potential indices by one. All coefficients in \eqref{V} are fixed, across time, objectives and tunings. The energy uses future positions relative to $k$. It is evaluated on an existing trajectory, and the initial window will be bounded in terms of just the two given positions.

\subsection{Selecting an inequality by linear dependence}
Let $Y_j$ be four fixed linear combinations of $X_1,\ldots,X_{16}$, and $H_a$ four fixed linear combinations of the full window. Their row coefficients are specified below. Put $s=(1,1,1/2,1/2)$ and define
\begin{equation}\label{signs}
 R_{a,\sigma}=\left\langle H_a,\sum_{j=0}^3\sigma_j s_jY_j\right\rangle,
 \qquad 0\le a\le3,\quad \sigma_a=1,\quad \sigma_j\in\{-1,1\}.
\end{equation}

\begin{lemma}\label{choice}
If the four vectors $s_jY_j$ are linearly dependent, then for any $H_0,\dots,H_3$ at least one of the 32 tests \eqref{signs} is nonpositive.
\end{lemma}
\begin{proof}
Take a nontrivial relation $\sum_j c_j s_jY_j=0$. Select $a$ maximizing $|c_a|$ and divide by $c_a$. The normalized coefficients lie in the face $c_a=1$, $|c_j|\le1$. On this face the linear functional $\langle H_a,\sum_j c_j s_jY_j\rangle$ vanishes somewhere, so its minimum at a vertex is at most zero. It is essential that the same $H_a$ be used at all eight vertices.
\end{proof}

\begin{lemma}[Finite certificate]\label{cert}
For the tables specified in Section~\ref{sec:check}, in every dimension,
\begin{equation}\label{Vbound}
 \eta E_k\le V_k\le 2\norm{X}_F^2 .
\end{equation}
For each $(a,\sigma)$ the corresponding weights $w_{ij}\ge0$ satisfy
\begin{equation}\label{branch}
 V_k-V_{k+1}+R_{a,\sigma}
 -\sum_{i\ne j}w_{ij}D_{ij}-\eta\norm{X}_F^2\ge0 .
\end{equation}
The sum ranges over ordered pairs of vertices in $\{0,\ldots,16\}$.
\end{lemma}

\subsection{Proof of the finite certificate}\label{sec:check}
Table~\ref{data} specifies the five files in \fcode{certificates/box3/}. Each data entry is an integer divided by $M=10^{10}$, except for the four unscaled labels in a multiplier row. Headers identify the columns. Row order starts at zero for $P,Y,H$ and at one for $(u,v)$.

\begin{table}[ht]
\centering\small
\caption{Exact inputs for the common energy and the 32 tests.}\label{data}
\begin{tabular}{@{}lll@{}}
\hline
File & Shape & Meaning\\
\hline
\fcode{storage.csv}&$17\times17$&Symmetric matrix $P$\\
\fcode{potential.csv}&$15\times2$&Columns $u,v$ in \eqref{V}\\
\fcode{projection.csv}&$4\times16$&Rows producing $Y_j$ before multiplication by $s_j$\\
\fcode{left.csv}&$4\times18$&Rows producing $H_a$\\
\fcode{multipliers.csv}&$32\times276$&$a$, three free signs, then the 272 directed weights\\
\hline
\end{tabular}
\end{table}

\begin{proof}[Proof of Lemma~\ref{cert}]
The routine \fcode{lower} in \fcode{audit\_dimension.py} verifies
\[
 P-\eta I\succ0,\qquad \tr P=1-10^{-10},\qquad 0\le u_i,v_i\le2 .
\]
By \eqref{anchor}, the potential contribution is between zero and $\norm{Z_k}_F^2/2$. Since the largest eigenvalue of $P$ is at most its trace, this proves the stronger bounds $\eta\norm{Z_k}_F^2\le V_k\le2\norm{Z_k}_F^2$, hence \eqref{Vbound}.

The three free signs are in increasing index order with $a$ omitted. Each label occurs exactly once among the $4\cdot2^3$ choices. The columns $w_{ij}$ are in lexicographic order, omitting $i=j$. Check nonnegativity and, with $\Delta_i=u_i-v_i$ and $\Delta_0=\Delta_{16}=0$, check
\[
 \sum_{j\ne i}(w_{ij}-w_{ji})=\Delta_i-\Delta_{i-1},\qquad 1\le i\le16 .
\]
Indeed the coefficient of $p_i$ from the energy difference is $-\Delta_i+\Delta_{i-1}$ and the weighted gaps contribute the opposite coefficient. This removes all the unknown potential values. Substitution of \eqref{subst} leaves a sum over spatial coordinates of copies of a single scalar quadratic form $Q_b$ in 18 variables. This step does not make an independent choice of signs for each coordinate.

For a reproducible matrix test let $e_i$ be the coordinate vectors of $\R^{18}$. At $b=b_0-\eps,b_0,b_0+\eps$ respectively, form $M_-,M_c,M_+$ by
\[
 M_{ii}=Q_b(e_i),\qquad
 2M_{ij}=Q_b(e_i+e_j)-Q_b(e_i)-Q_b(e_j)\quad(i\ne j),
\]
where $M_{ij}$ here denotes an entry of the matrix being formed. For fixed positions \eqref{subst} is affine in $b$, so the matrix has degree at most two. At $t=(b-b_0+\eps)/(2\eps)$ it is exactly
\begin{equation}\label{bern}
 (1-t)^2M_-+t(1-t)(4M_c-M_--M_+)+t^2M_+ .
\end{equation}
The middle matrix includes both mixed products. Evaluating just the two endpoints would not suffice.

All three coefficient matrices in \eqref{bern} are positive definite for every row. Here is one way to check the assertion using only integers. Clear positive denominators, reverse the variable order, and start with $p=1$. At pivot $d=A_{kk}$ require $d>0$, replace the trailing block by
\[
 A_{ij}\ \longleftarrow\ (dA_{ij}-A_{ik}A_{kj})/p,\qquad i,j>k,
\]
and set $p=d$. All divisions are exact. Each update is a positive multiple of the Schur complement. Including $P-\eta I$, the $17+32\cdot3\cdot18=1745$ pivots are positive. This proves \eqref{branch} for all $0\le t\le1$. The outer curvature bounds already covered the two other parameter intervals.
\end{proof}

\lead{Finding the data.}
The two modes in \cite{PV} suggested the four projection rows, obtained from rounded, normalized sine and cosine samples of length 13 and padded with zeros. With the right rows fixed, the coefficients of the left rows, the common energy and the multipliers enter the matrix inequalities linearly. The search can therefore use semidefinite feasibility with a positive margin. Verification uses only the final rational tables. No assumption about the spectrum of a trajectory enters Lemma~\ref{choice}.

\section{Global convergence and the geometry of failure}\label{sec:lower}
\begin{proof}[Proof of Theorem~\ref{main}, part 1 for $s=3$]
If $d\le3$, Lemma~\ref{choice} applies on every window. Using its nonpositive test in \eqref{branch} and dropping the nonnegative weighted gaps gives
\begin{equation}\label{contraction}
 V_{k+1}\le V_k-\eta\norm{X}_F^2
 \le(1-\eta/2)V_k=\delta_3 V_k .
\end{equation}
It remains to control $V_{-1}$. Write $g(x)=\nabla f(x)/L$ in the translated coordinates. Adding the two inequalities of the form \eqref{edge} for $f/L$ at $x$ and zero gives $\ip{g(x)}{x}\ge\norm{g(x)}^2$. Since $0<G\le2(1+b)$ and $1+b\le5/3$,
\[
 \norm{(1+b)x-Gg(x)}^2
 \le(1+b)^2\norm{x}^2-G(2(1+b)-G)\norm{g(x)}^2
 \le\tfrac{25}{9}\norm{x}^2 .
\]
For any vectors $u,v$, Young's inequality gives
$\norm{u-bv}^2\le(5/4)\norm{u}^2+5b^2\norm{v}^2$.
As $b^2\le2/5$ and $125/36+1/2<4$, the recurrence implies
\[
 E_{k+1}+\tfrac12 E_k\le4(E_k+\tfrac12 E_{k-1})\qquad(k\ge0).
\]
In particular each of $E_{-1},\ldots,E_{16}$ is at most $4^{18}(E_{-1}+E_0)$. Now use \eqref{Vbound} at times $k$ and $-1$ and iterate \eqref{contraction} exactly $k+1$ times. This gives \eqref{rate} since $2/\eta=4000000$.
\end{proof}

We record a consequence in every finite dimension. It quantifies why a nonconvergent trajectory cannot be assembled solely from pieces that are nearly three-dimensional, even if the approximating plane changes with time.

\begin{proposition}[Separation from affine three-planes]\label{flat}
Suppose $q\in\B$ and a trajectory of an admissible objective fails to converge. For infinitely many $k$, every affine subspace $S$ of dimension at most three satisfies
\begin{equation}\label{flatness}
 \left(\sum_{i=1}^{13}\operatorname{dist}(x_{k+i},S)^2\right)^{1/2}
 >\frac{1}{200000}\left(\sum_{i=0}^{17}E_{k+i}\right)^{1/2}.
\end{equation}
\end{proposition}
\begin{proof}
Put $N=\norm{X}_F$. If $\min_{a,\sigma}R_{a,\sigma}\le\eta N^2/2$ eventually held on every window, \eqref{branch} and \eqref{Vbound} would give $V_{k+1}\le(1-\eta/4)V_k$ from then on. Hence on infinitely many windows all tests exceed $\eta N^2/2$. Fix one such window, necessarily with $N>0$.

Write $W$ for rows 1 through 13 of $X$ and $J=I-\mathbf1\mathbf1^\top/13$. The last three entries in each projection row vanish. Let $F$ be the $4\times13$ matrix of the remaining coefficients after row scaling by $s_j$, so its product $FW$ has rows $s_jY_j$. Direct squared-norm checks using Table~\ref{data} give
\[
 \norm{H_a}\le N/100,\qquad \norm{F}_F<2,\qquad
 \norm{F(I-J)}_F<10^{-10}.
\]
For the last check, the four unscaled integer row sums are $-1,0,-1,0$.
Project the rows of $W$ orthogonally onto $S$ to form $W'$. Since $\rank(JW')\le3$, Lemma~\ref{choice} applied to the rows of $FJW'$ with the original $H_a$ gives one nonpositive test. The identity
$FW-FJW'=FJ(W-W')+F(I-J)W$ avoids any estimate of the
distance from the affine space to the origin. Thus replacing
$FJW'$ by $FW$ changes this test by at most
\[
 \norm{H_a}\norm{\sigma}_2\norm{FW-FJW'}_F
 \le\frac{2N}{100}\left(2\norm{W-W'}_F+10^{-10}N\right).
\]
For $\norm{W-W'}_F\le N/200000$ this is strictly less than $\eta N^2/2$, a contradiction. Translating back preserves the assertion since $S$ was arbitrary.
The formal proof \fcode{HB.Box.Flat.separation} uses the infimum of
squared distances to $a+S$ with $\dim S\le3$. It first excludes
approximating lists with error at most $N/190000$, leaving slack
to take the infimum and obtain \eqref{flatness}.
\end{proof}

\section{An integer cycle in dimension four}\label{sec:cycle}
For both four-dimensional constructions we use the inner bounds
\begin{equation}\label{inner}
 \ell=(G_0+\eps)(m_0+\eps),\qquad U=G_0-\eps,\qquad
 Gm\le\ell<U\le G .
\end{equation}
A function $\Phi$ with strong convexity $\ell$ and gradient Lipschitz constant $U$ gives an admissible $f=\Phi/\alpha$. In this section $X_i$ denotes a phase point, with indices taken modulo 13. Reflect the rows of Table~\ref{short} by $X_{13-i}=(u,-v,w,-z)$ for $X_i=(u,v,w,z)$ and $1\le i\le6$.
\begin{table}[ht]
\centering\small
\caption{Seven rows specifying all phases of the free-initialization orbit.}\label{short}
\begin{tabular}{@{}rrrrr@{}}
\hline
$i$ & $u$ & $v$ & $w$ & $z$\\\hline
0&2704&0&5638&0\\
1&1536&2225&680&5597\\
2&-959&2528&-5474&1349\\
3&-2625&647&-1999&-5272\\
4&-2024&-1793&4992&-2620\\
5&326&-2684&3203&4640\\
6&2394&-1256&-4220&3739\\
\hline
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{main}, part 2 for $s=3$]
Define
\[
 a_i=\frac{(1+b-\ell)X_i-bX_{i-1}-X_{i+1}}{U-\ell}.
\]
For $\tau=(b-b_0)/\eps$ and $D_c=1150974507903$, exact substitution gives
\begin{align*}
 D_c a_i={}&839912477903X_i-326957000000X_{i-1}\\
           &-524700000000X_{i+1}+52470000\tau(X_i-X_{i-1}).
\end{align*}
For each $i\ne j$ expand $D_c^2\ip{X_i-a_i}{a_i-a_j}=c_0+c_1\tau+c_2\tau^2$. The 156 pairs give
\[
 \min_{i\ne j}(c_0-|c_1|-|c_2|)=103005556959123886280310000>0,
\]
attained at $(7,8)$. The routine \fcode{small\_cycle} obtains the coefficients by evaluating at $0,1,-1$. Thus all support inequalities are strict for $|\tau|\le1$.

Let $K$ be the convex hull of the $a_i$. The inequalities imply $\ip{X_i-a_i}{v-a_i}\le0$ for every $v\in K$, so $a_i$ is the Euclidean projection $P_K(X_i)$. Define
\begin{equation}\label{proj}
 \Phi(x)=\tfrac\ell2\norm{x}^2+
 (U-\ell)\max_{v\in K}\{\ip{x}{v}-\tfrac12\norm{v}^2\}.
\end{equation}
The maximum term is convex as a supremum of affine functions. Completing a square gives the unique maximizer $P_K(x)$. The two projection inequalities for $x$ and $y$ imply $\norm{P_K(x)-P_K(y)}^2\le\ip{P_K(x)-P_K(y)}{x-y}$, hence nonexpansiveness. Comparing the maximizing values at $x$ and $x+h$ bounds the linearization error of the maximum term between zero and $\norm{h}\norm{P_K(x+h)-P_K(x)}\le\norm{h}^2$. It follows that $\nabla\Phi(x)=\ell x+(U-\ell)P_K(x)$ is $U$-Lipschitz.

At $X_i$ this gradient equals $(1+b)X_i-bX_{i-1}-X_{i+1}$.
Starting at $(x_{-1},x_0)=(X_0,X_1)$ realizes the orbit.
Its 13 phases are distinct, and the determinant with rows $X_i-X_0$
for $1\le i\le4$ is $231109649146923$. Thus the cycle has least period
13 and its affine span is $\R^4$. Both facts are checked in Lean,
the latter in \fcode{HB.BoxCycle.full\_affine}.
\end{proof}

\section{A smooth example accessible from rest}\label{sec:rest}
We prove Theorem~\ref{rest} by prescribing a gradient on neighborhoods
of an approximate trajectory. The reference positions are affine in
the momentum and become exactly periodic. A quadratic estimate keeps
the true trajectory inside the prescribed neighborhoods, including at
the transition to the cycle.

\subsection{A potential with prescribed affine pieces}
Use \eqref{box} and keep $\ell,U$ from \eqref{inner}. The file
\fcode{certificates/prefix/support.csv} specifies $Y_0,\ldots,Y_9$
and a new list $X_0,\ldots,X_{12}$. Divide the four position entries
and two height entries by $10^{12}$. In particular
\[
 Y_0=10^{-12}(814000986676,-109226991168,1624855066573,16229086699).
\]
Set $Y_{-1}=Y_0$. Use 22 labels, with $z_i=Y_i$ for $0\le i\le8$
and $z_{9+j}=X_j$ for $0\le j\le12$. Write $z_i^-,z_i^+$ for the
preceding and following entries in the corresponding list, with
cyclic indexing for the $X_j$. The point $Y_9$ supplies the successor
of $Y_8$ and has no label of its own. Interpolate the columns
\fcode{phi\_minus} and \fcode{phi\_plus} linearly between the momentum
endpoints to obtain the heights $p_i$. Put
\begin{align*}
 c_i&=(1+b)z_i-bz_i^--z_i^+,&
 a_i&=(c_i-\ell z_i)/(U-\ell),\\
 d_i&=z_i-a_i,& h_i&=p_i-\ip{d_i}{a_i}.
\end{align*}
Take $K=\operatorname{conv}\{(d_i,h_i):0\le i<22\}$ and define
\begin{equation}\label{dual}
 B(x)=\max_{(d,h)\in K}\big\{\ip{x}{d}-\tfrac12\norm{d}^2+h\big\},
 \qquad \Phi(x)=\tfrac U2\norm{x}^2-(U-\ell)B(x).
\end{equation}
Compactness gives a maximizer $(P(x),H(x))$.
Optimality along each segment in $K$ gives
\[
 \ip{x-P(x)}{d-P(x)}+h-H(x)\le0\qquad ((d,h)\in K).
\]
Conversely, this inequality suffices for maximality by expanding
the square. Applying it twice gives
$\norm{P(x)-P(y)}^2\le\ip{x-y}{P(x)-P(y)}$, which also proves
uniqueness of the first coordinate. Comparison of maximizing values, as in
\eqref{proj}, gives $\nabla B=P$. Both $P$ and $I-P$ are nonexpansive. In particular
$\nabla\Phi=\ell I+(U-\ell)(I-P)$ is $U$-Lipschitz, and the unit
upper model for $B$ gives the $\ell$ lower model for $\Phi$.
At any $x$ for which
\begin{equation}\label{plane}
 h_j-h_i+\ip{d_j-d_i}{x-d_j}\ge0\qquad(i\ne j),
\end{equation}
the displayed optimality inequality holds for $(d_j,h_j)$ at every
vertex and hence on $K$. Thus $\nabla\Phi(x)=Ux-(U-\ell)d_j$. In particular, at
$x=z_j$ the prescribed value is $c_j$.

\subsection{A finite certificate for an infinite reference sequence}\label{sec:tail}
Put $\tau=(b-b_0)/\eps$ and let $A_n$ correspond to time $n-1$.
The tables \fcode{pa} and \fcode{pb} in \fcode{Research/RestData.lean}
give
\[
 A_n=\frac{\mathtt{pa}(n)+\tau\,\mathtt{pb}(n)}{D},
 \qquad D=1150974507903\cdot10^{16}\qquad(0\le n<118).
\]
Here $A_0=A_1=Y_0$, $A_{i+1}=Y_i$ for $0\le i\le9$,
and $A_{105+j}=X_j$ for $0\le j<13$. Extend the last 13 entries
periodically. In the same file the pairs \fcode{da}, \fcode{db}
give the affine coefficients of $D d_i$, and \fcode{h0},
\fcode{h1}, \fcode{h2} give the quadratic coefficients of $D^2h_i$.
The proof can take these tables directly as its data.

At update $n$ choose label $j=n$ if $n<9$ and
$j=9+(n\bmod13)$ otherwise. Define the residual
\[
 R_n=(1+b-U)A_{n+1}-b A_n+(U-\ell)d_j-A_{n+2}.
\]
For $0\le n<118$, the integer tests in \fcode{RestData} give
\begin{align*}
 \norm{d_i}_\infty&\le1,\\
 h_j-h_i+\ip{d_j-d_i}{A_{n+1}-d_j}&\ge10^{-7}\quad(i\ne j),\\
 \norm{R_n}_\infty&\le10^{-10}\quad(n<105),\qquad
 R_n=0\quad(n\ge105).
\end{align*}
Each scalar expression has degree at most two in $\tau$. After
clearing positive denominators, a lower bound for $a+b\tau+c\tau^2$
is $a-|b|-|c|$, and an absolute upper bound is $|a|+|b|+|c|$.
The last 13 rows of tests repeat for all later times. The phase points are
distinct already in their second coordinate.
For $\norm{x-A_{n+1}}_\infty\le10^{-8}$ the left side of
\eqref{plane} changes by at most $8\cdot10^{-8}$, so the indicated
affine gradient holds on this whole box.

\subsection{Smoothing and tracking}
Convolve $\Phi$ with a nonnegative even $C^\infty$ kernel of
integral one supported in $\{\norm{x}_\infty\le10^{-9}\}$.
This local smoothing follows the approach of
\cite[Sections 4--5]{GTD}. Affine gradient pieces around a transient
and a cycle also occur in \cite[Proposition 10]{Liu}.
The convolution $\widetilde\Phi$ is smooth. Averaging translated
quadratic models preserves both curvature bounds, and the zero first
moment preserves the affine gradient when
$\norm{x-A_{n+1}}_\infty\le2\cdot10^{-9}$.
Use $f=\widetilde\Phi/\alpha$, which is admissible by \eqref{inner}.

For one coordinate of $x_{n-1}-A_n$ and $x_n-A_{n+1}$ write
$u,v$, respectively. When the affine formula applies, the next
error is $cv-bu+r$, where $c=1+b-U$ and $r$ is that coordinate
of $R_n$. For $Q(u,v)=v^2-cuv+bu^2$ we have
\begin{equation}\label{err}
 \tfrac34 v^2\le Q(u,v),\qquad
 Q(v,cv-bu+r)\le\tfrac45 Q(u,v)+5r^2 .
\end{equation}
Indeed $c^2\le b\le16/25$ on the box. Completing a square proves the
first inequality. For the second, the left side plus
$\tfrac14 Q(v,cv-bu-4r)$ equals $\tfrac54 b Q(u,v)+5r^2$.

The initial bounds of Theorem~\ref{rest} imply $Q\le10^{-18}$
in each coordinate, since $Q(u,v)\le2(u^2+v^2)$. The first inequality
in \eqref{err} places the current iterate in the required box.
The second preserves $Q\le10^{-18}$, because $|r|\le10^{-10}$.
This induction justifies every update. Once $n\ge105$, the residual
vanishes and $Q$ decays geometrically. Since $105-1=8\cdot13$,
the limiting phase at time $k$ is $X_{k\bmod13}$.
Applying the argument from reference index $105+j$ gives the exact
cycle and the local attraction assertion for each phase pair.
This is the proof in \fcode{HB.Rest.realized}.
\hfill\qedsymbol

The separate arithmetic checks in \fcode{audit\_dimension.py}
and \fcode{power\_check.py} use the same sample data. They propagate
the unforced error recurrence starting at $Y_8-X_8,Y_9-X_9$ and
check the support gaps for 110 subsequent steps. The proof above
uses the integer residual bounds throughout.

\section{What is formalized in Lean}\label{sec:lean}
The reference development verifies both dimension gaps. It includes
the arbitrary-scale constructions, attraction from rest, the
affine-plane bound, the scalar rank example, the harmonic comparison
and the identification of both algebraic thresholds. The spectral
transfer is proved first with explicit hypotheses. The reference
development then constructs the data for both applications.
Table~\ref{map} gives the starting declarations for the first box.

\begin{table}[ht]
\centering\small
\caption{Correspondence with the Lean statements.}\label{map}
\begin{tabular}{@{}lp{0.56\linewidth}@{}}
\hline
Declaration & Quantifiers and conclusion\\
\hline
\fcode{HB.Box.converges} & Arbitrary $L>0$, $d\le3$, both starts free, a stationary global minimum, convergence and \eqref{rate}.\\
\fcode{HB.BoxCycle.realized} & $L=1$, actual Fr\'echet derivative, both curvature models, Lipschitz gradient, 13 phases and no limit.\\
\fcode{HB.Box.dimension\_gap} & Both normalized conclusions at each triple.\\
\fcode{HB.Box.complete\_box} & Closed ball in the product metric contained in the region of simultaneous conclusions.\\
\fcode{HB.Box.open\_gap} & Center in the interior of that region.\\
\hline
\end{tabular}
\end{table}

\lead{Conventions.}
The index $n$ in Lean corresponds to $k=n-1$. Euclidean squared norms are sums of coordinate squares. The product metric on parameter triples uses the maximum of the three distances, as checked by \fcode{closed\_ball\_iff}. The convergence interface assumes the lower first-order model and the squared Lipschitz inequality for a vector field $g$. Taking $g=\nabla f$ supplies these hypotheses. Conversely, the lower model in both directions and Lipschitz continuity bound the first-order remainder by $O(\norm{h}^2)$, so this interface allows no spurious choice of gradient. Lower dimensions are embedded by adjoining zero coordinates and a quadratic on the complementary subspace. For the witness with $L=1$, the actual derivative is proved explicitly. Scaling $f_1$ to $Lf_1$ with $\alpha=G/L$ leaves the orbit unchanged. The two orders of the tuning coordinates are related by $(G,b,m)\mapsto(m,b,G)$.

\lead{Integer scaling.}
With $D=1151313051603$ and $M=10^{10}$ the formal energy is $\widehat V_n=MD^2 V_{n-1}$. The gradient and potential slots use $DA_i$ and $D^2p_i$. Only one coordinate carries the scalar potential. For the first box the three coordinates share the same sign test. For $S_n=D^2\sum_{i=0}^{17}E_{n-1+i}$ the formal estimates are
\[
 5000D^2 E_{n-1}\le\widehat V_n\le2M S_n,\qquad
 \widehat V_{n+1}\le\widehat V_n-5000S_n.
\]
These weaker estimates suffice for \eqref{rate} without the stronger 17-row estimate in Section~\ref{sec:check}. The integer projection rows represent $2Ms_jY_j$ and the left rows $MH_a$. Each branch clears \eqref{branch} by the factor $4M^2D^2$.

\lead{Two verification paths.}
The arithmetic audit uses polarization and elimination. Lean
checks sums of squares for both endpoint forms and the sum of the
two mixed forms in \eqref{bern}. There are $32\cdot3=96$ decrease
identities and six identities for the energy bounds. A generator
rounds approximate Cholesky factors and completes each integer
remainder with squares of single variables and signed pairs. In each
of these 102 identities, and in the 186 identities for the second
box, the final list includes one strictly positive square of every
relevant coordinate. The \fcode{strong} declarations check these
terms as well as the complete polynomial identities. They give
positive definiteness directly. The pivot counts refer to the
separate elimination algorithm. The generator and its numerical
approximations are outside the trusted base.

To check a large polynomial identity efficiently, \fcode{BoxFast} assigns exponents to the 18 variables so that different unordered pairs have different exponent sums. Potential terms use disjoint slots. Lean checks the allowed forms, the decoder and a bound on the sum of absolute coefficients strictly below the radix $2^{180}$. If the packed integer is zero, reduction modulo the radix forces the lowest signed coefficient to vanish. Division and induction give the same conclusion for every coefficient. This explains the exactness of the test. The four-dimensional proof separately verifies the integer support inequalities and the analytic construction \eqref{proj}.

\lead{The five-dimensional estimate and the 21-cycle.}
The declaration \fcode{HB.Five.converges} in \fcode{FiveSix.lean} gives the uniform estimate on the full outer box of Theorem~\ref{direct}. The checker \fcode{FiveFast} uses the same signed radix argument as above, now for 28 position variables. For $j=1$, \fcode{HB.SixCycle.realized} supplies the period-21 example and \fcode{HB.Five.complete\_box} gives the closed inclusion.
For the larger boxes, \fcode{HB.Five.box500} and \fcode{HB.Five.box4000} in \fcode{FiveLarger.lean} give the two closed inclusions. In the namespace \fcode{HB.SixCycle.Wide}, the declarations \fcode{lower500}, \fcode{lower4000}, \fcode{attained} and \fcode{windows} verify the two enlarged cases in Section~\ref{sec:direct}. For the baseline minimum and an attaining pair see \fcode{margin\_lower} and \fcode{margin\_attained} in \fcode{HB.SixCycle.Data}. The proof of \fcode{cycles\_on\_box} uses \fcode{strict\_support} for every real momentum in the interval and realizes the same 21 positions. The declarations \fcode{HB.Five.box\_geometry} and \fcode{HB.Five.overlap500} check the relative locations of the boxes and the overlap with the one-sided segment.

The theorem \fcode{HB.Five.threshold} applies to every pair satisfying the algebraic predicate of Section~\ref{sec:direct}. The unconditional statement \fcode{HB.Five.appendix\_b} includes existence. Uniqueness follows separately from \fcode{HB.SixCycle.Critical.certified\_unique}. The direct proof does not use the spectral argument in Theorem~\ref{transfer}.

\lead{Additional declarations.}
The following names are relative to \fcode{HB}.
The theorem \fcode{Rest.\allowbreak{}realized} fixes the rest point and the
thirteen phase positions before the tuning and $L$. It includes
both closed-ball statements of Theorem~\ref{rest}.
The quantifiers in \fcode{Box.\allowbreak{}Flat.\allowbreak{}separation} allow the comparison
plane to be chosen after the late window. The scalar example has its two ranks verified by \fcode{ScalarCycle.\allowbreak{}gram\_\allowbreak{}rank} and \fcode{average\_\allowbreak{}rank}.
The declarations \fcode{BoxCycle.\allowbreak{}full\_\allowbreak{}affine},
\fcode{Harmonic.\allowbreak{}margin\_\allowbreak{}bound} and \fcode{Harmonic.\allowbreak{}realized}
treat the affine span of the integer list and the comparison in
Appendix~\ref{app:old}. The common sequences and change of units
are explicit in \fcode{Four.\allowbreak{}rescaled\_\allowbreak{}common} and
\fcode{SixCycle.\allowbreak{}rescaled\_\allowbreak{}common}. In \fcode{SixCycle.\allowbreak{}Critical.\allowbreak{}Trig},
\fcode{identified} and \fcode{unique\_\allowbreak{}trig\_\allowbreak{}root} connect the
algebraic certificate to the trigonometric determinant.

Within \fcode{SpectralGap}, \fcode{cited10} and \fcode{cited21}
state the transfer with explicit hypotheses.
The declarations \fcode{unconditional10\_at\_M8} and
\fcode{unconditional21\_at\_M3} discharge those hypotheses at
the roots of the two specified equations. The files
\fcode{RZTenIdentification} and \fcode{RZAuxThreshold} identify the
roots and their normalizations. The existence statements
\fcode{unconditional10} and \fcode{unconditional21} require no
pointwise input. In \fcode{Box.Flat}, \fcode{energy\_bounds17}
proves the stronger window estimate of Section~\ref{sec:check}.

\lead{Reproduction.}
From \fcode{reference/} in the extracted archive, run the arithmetic
checks with Python 3.10 or later, assertions enabled and only the
standard library.
\begin{quote}\small\ttfamily
python3 -B certificates/audit\_dimension.py\\
python3 -B certificates/power\_check.py\\
python3 -B certificates/harmonics.py\\
python3 -B certificates/audit\_five\_six.py\\
python3 -B certificates/review\_threshold.py\\
python3 -B certificates/review\_spectral.py
\end{quote}
The fourth script reconstructs the five-dimensional matrices and
the three sets of six-dimensional support inequalities directly from
the tables. The final two scripts check the arithmetic for the
algebraic threshold and the spectral argument, respectively.
For optional regeneration of the Lean data, use a disposable copy and
the instructions in \fcode{README.md}.

To identify the inputs used here, concatenate
\fcode{Research/SixCycleData.lean} and the ten CSV files under
\fcode{certificates/}, with the CSV files in lexicographic path order.
Use LF line endings and no separators. The SHA-256 digest, split
across two lines, is
\begin{center}\small\ttfamily
7fc737a8e39cb3e3aa2c7539d9d0a4ff\\
f8cfcb4749c8ce7a9e2b7fab7720a44a
\end{center}

The reference package selects Lean 4.28.0 and pins Mathlib in its
manifest. The first build requires access to those dependencies.
Run the following commands in the same directory.
\begin{quote}\small\ttfamily\begin{minipage}{\linewidth}
set -eu\\
export LEAN\_NUM\_THREADS=1\\
lake exe cache get\\
lake build\\
lake env lean -s65536 Research.lean > axioms.txt\\
python3 -B audit.py axioms.txt
\end{minipage}\end{quote}
The reference package has 216 modules under \fcode{Research/}.
The top-level file \fcode{Research.lean} requests axiom reports for
434 declarations. The audit permits only \fcode{propext},
\fcode{Classical.choice} and \fcode{Quot.sound}.

\lead{Comparison with explicit statements.}
The Lean 4.37.1 port selects nine statements in the namespace
\fcode{GapPaper}.
\begin{itemize}
\renewcommand{\labelitemi}{\(\bullet\)}
\item \fcode{gap\_three\_four} gives the first row of Theorem~\ref{main}
at $L=1$, including the rate and a period-13 witness.
\item \fcode{gap\_five\_six} gives the second row at $L=1$ on
$\B_{6,500}\cup\B_{6,4000}$. This is all of $\B_6$ since the
radius-one box is contained in the concentric radius-500 box,
with radii measured in units of $10^{-16}$.
\item \fcode{boxes\_disjoint} proves that the two enlarged closed
boxes do not meet.
\item \fcode{smooth\_from\_rest} gives the common start, phases,
smooth objective at each scale and the two basins of attraction.
\item \fcode{affine\_separation} gives Proposition~\ref{flat}
in arbitrary finite dimension, with the two initial positions free.
\item \fcode{common\_positions} chooses one sequence before the
tuning in the union of the two enlarged six-dimensional cubes.
\item \fcode{cycling\_interiors} proves both inclusions in
\eqref{incl} and both nonempty interiors in the order $(m,b,G)$.
It excludes every lower-dimensional period $K\ge3$.
\item \fcode{spectral\_ten} and \fcode{spectral\_twenty\_one}
prove existence and uniqueness in $[2.61,2.62]$ and $[0,1/100]$,
respectively.
Every root in the interval has the low-dimensional neighborhood
and one-sided interior properties of Theorem~\ref{transfer}.
The statements specify the integer polynomial and the three-by-three
determinant, respectively. Neither asks for a certificate.
\end{itemize}
In the first two statements the witness can depend on the tuning.
The rest and common-position statements also test the stronger order
of quantification for the phase positions. The comparison covers
only the listed statements. The explicit length of the interval
in Theorem~\ref{direct} is a further reference result.

The reference run passed the six arithmetic checks and the Lean build, including the axiom audit.
The question and solution modules were elaborated separately.
The diagnostic compared the eleven definitions, including their bodies, and all
selected theorem types. Lake Comparator checked the exported
statements and allowed axioms under Linux \texttt{bubblewrap}
isolation. The default Lean kernel and both external kernels,
con-ron and NanoDa, accepted the solution export.
The only theorem holes are in \texttt{Challenge.lean}, which specifies
the questions. The proofs do not import this module.
The table identifies private GitHub Actions runs. These runs do not
constitute registration with Palomar.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
Lean & Git commit & Actions run\\
\hline
4.28.0 & \texttt{faa04d39c8578fe9397b5b251bb848e6b68fd0dd} & \texttt{52222043668}\\
4.37.1 & \texttt{9add312c92df7f3ddf478da35b0197f2a54b841b} & \texttt{52221484585}\\
\hline
\end{tabular}
\end{center}

\lead{Verification supplement.}
The archive {\small\texttt{01-dimension-gap-verification.zip}} contains
the two source trees listed above, under \texttt{reference/} and
\texttt{comparison/}, respectively. A separate rational calculation
uses the impulse response of the scalar recurrence to bound the
remainder in the tail estimate of Theorem~\ref{rest}. It checks
462 initial and 2310 transient support gaps.
This additional check in \texttt{audit/} is separate from the Lean proofs and the two recorded runs.
The SHA-256 digest of the archive is
\begin{center}
\small\ttfamily
74abafaa7ca1286bd32f873114b47526\\
e866d6cc3bd44df78d099bdf70925776
\end{center}

\section{Discussion}\label{discussion}
The two certificates isolate the role of dimension in a convergence
proof. The projection rows are guided by candidate frequencies, but the
decrease bound uses only linear dependence and the interpolation
inequalities along the trajectory. The scalar example illustrates why
frequency counts alone can overestimate the dimension needed for a
cycle. The bounds in \eqref{rate} are uniform but too conservative
for predicting practical convergence times.

The spectral argument in Appendix~\ref{app:transfer} yields
neighborhoods without explicit radii. It uses the contact patterns
of \cite{RZ}. The finite certificates give explicit boxes
and rates. In particular the radii in \eqref{smallbox} are sufficient
bounds, with no optimality claim. The global boundary of the separation
region remains open. A further question is whether a rest start can
approach a nonconstant six-dimensional cycle on these boxes.
Extending the two finite certificates to every successive pair
$(2r-1,2r)$ would require new constructions.

A companion manuscript, \emph{Phase Convergence and Drift at a
Period-21 Threshold of the Heavy-Ball Method}, studies a different
question at the same three-frequency threshold. It asks whether
each residue class of a trajectory modulo 21 converges. An exact
nonconstant 21-cycle already fails to converge in the sense of the
present paper, even though each residue class is constant. Both
developments include the same 30 auxiliary Lean modules for the
period-21 calculation and its dependencies. Each builds on its own.
The proof here uses neither the phase-convergence theorem nor the
construction of a drifting trajectory.

\section*{Research process and use of AI}
Yaozhi Tang directed the project, selected the questions to pursue
and requested extensions to higher dimensions, larger parameter
boxes, formal proofs and repeated checks. AI systems working through
OpenAI Codex developed the mathematical arguments, searched for
certificates, wrote the Lean proofs and Python verification programs,
investigated related work and drafted and revised the manuscript.
Additional AI sessions challenged the arguments and repeated
calculations. These activities included simulated referee reports.
The author has not independently
verified the mathematical arguments. No external human peer review is
claimed.

Section~\ref{sec:lean} specifies which statements were checked
formally. The match between each formal statement and its mathematical
interpretation, the arguments outside the formalization and the
assessment of earlier work require separate judgment.

\appendix
\section{Comparison with the earlier two-frequency construction}\label{app:old}
This appendix quantifies how much of the upper bound follows from the weights in \cite[Proposition 3.13]{PV}. It is independent of the proof of the lower bound. Identify $\R^4$ with $\mathbb C^2$ with its real Euclidean inner product. Put $\theta_j=2\pi j/13$, $c_j=\cos\theta_j$ and $(w_2,w_3)=(149,648)/797$. Use $X_t=(\sqrt{w_j}\exp(\mathrm{i}t\theta_j))_{j=2,3}$ in place of Table~\ref{short}, with the same inner bounds \eqref{inner}.

In block $j$, the vector $a_t$ is obtained from $X_t$ by multiplication by
$(z_j-\ell-\mathrm{i}(1-b)\sin\theta_j)/(U-\ell)$, where $z_j=(1+b)(1-c_j)$. Taking the real part of the complex product yields
\begin{align*}
 (U-\ell)^2\ip{X_t-a_t}{a_t-a_{t+n}}
 &=\sum_{j=2,3}w_j\left[P_j(1-c_{nj})
 -\tfrac12(U-\ell)(1-b)(c_{(n-1)j}-c_{(n+1)j})\right],\\
 P_j&=(z_j-\ell)(U-z_j)-(1-b)^2(1-c_j^2).
\end{align*}
For each $1\le n\le12$, the coefficient of $b^2$ is
$-2\sum_{j=2,3}w_j(1-c_j)(1-c_{nj})\le0$. It suffices to test the
two momentum endpoints. All 24 lower bounds exceed $9\cdot10^{-5}$.
For reference, put
\[
 (a_1',\ldots,a_6')=(88545602,56806474,12053668,-35460489,-74851075,-97094182).
\]
Then $10^8 c_j\in(a_j',a_j'+1)$ for $1\le j\le6$.
Here is the root isolation used in \fcode{HarmonicTrig}. For
$T_k(\cos\theta)=\cos(k\theta)$ we have
\begin{align*}
 T_7(x)-T_6(x)&=(x-1)P(x),\\
 P(x)&=64x^6+32x^5-80x^4-32x^3+24x^2+6x-1 .
\end{align*}
Since $7\equiv-6\pmod{13}$, $P(c_1)=0$. Also
$1>c_1>\cos(\pi/6)>5/6$. All positive-degree coefficients of
$P(5/6+y)$ are positive, so the signs $-,+$ at the two endpoints
give
\[
 885456025653209895<10^{18}c_1<885456025653209896 .
\]
Starting with $c_0=1$, use $c_{k+2}=2c_1c_{k+1}-c_k$ and reduce
indices modulo 13. Outward interval bounds then give the six
displayed enclosures and the 24 inequalities. The separate script
\fcode{harmonics.py} isolates all six roots by sign changes.

The projection argument of Section~\ref{sec:cycle} now gives the
cycle. Its phases are distinct since the mode $2$ is coprime to 13.
In \fcode{HB.Harmonic}, \fcode{support\_id} proves the displayed
identity, \fcode{margin\_bound} the strict bound and
\fcode{realized} the orbit at $L=1$. The theorem
\fcode{HB.Four.rescaled\_common} treats both the integer and the
trigonometric positions for all $L>0$. The calculation here extends
the use of the published weights over the box. The dimension lower
bound comes from the independent decrease test.

\section{Open sets near two spectral thresholds}\label{app:transfer}
We follow the two algebraic configurations of Ren and Zheng
\cite{RZ}. We verify the pointwise data needed here and give a
transfer argument. An obstruction to approximate closure on a fixed
window and a spectral estimate control long segments. Continuation
then gives geometric convergence. For period 21 the formal proof
uses the five-dimensional estimate of Section~\ref{sec:direct} for
the pointwise exclusion. That estimate is established directly
without any spectral transfer.

Use $L=1$ and order the parameters as $(G,b,m)$. For arbitrary $L>0$,
replacing $f$ by $f/L$ and $\alpha$ by $G$ leaves the iterates
unchanged. Let $P_{10}$ and $P_{21}$ denote the points called
$P_{\rm alg}$ and $P_{21}$ in \cite[Theorems 1.1 and 1.2]{RZ},
after permutation. For $g_{10}$ use the zero of
$M_8=A_4^2-5B_4^2$ in $[2.61,2.62]$, with $A_4,B_4$ as in
\cite[Section 4.1]{RZ}. For $\kappa_{21}$ use the zero of the
active-lag determinant of \cite[Section 5.1]{RZ} in
$[0.00936,0.00937]$. The former root is unique by the calculation
below, the latter by Section~\ref{sec:direct}.
Throughout we use the algebraic definitions in Sections 4.1 and
5.1 of \cite{RZ}. The short decimals in their summary tables
locate the roots only. The printed error radii applied to those
rounded centers would not enclose the exact roots.
The rounded decimal $m_c$ in \eqref{smallbox} is a box coordinate,
with $m_*\ne m_c$ by \eqref{root21}.
\[
\begin{array}{cclcc}
 K & d & P_K & J & \text{signed lags }\mathcal L\\
 \hline
 10&3&(g_{10},97/200,1/20)&\{2,3\}&\{-9,-3,1,10\}\\
 21&5&(89631/40000,769/1250,\kappa_{21})&\{3,4,5\}&\{-25,-12,-4,1,9,21\}
\end{array}
\]

\begin{theorem}[Neighborhoods of the two thresholds]\label{transfer}
For each row there are a neighborhood $\mathcal U$ of $P_K$, $C<\infty$ and $0<\rho<1$ such that for all $q\in\mathcal U$, all admissible objectives in dimensions at most $d$ and all initial pairs,
\[
 \norm{x_k-x_*}\le C\rho^k(\norm{x_{-1}-x_*}+\norm{x_0-x_*})\qquad(k\ge0).
\]
For every sufficiently small $h>0$, $P_K+(h,0,0)$ belongs to
the interior of the intersection of the set satisfying this bound
and the set admitting a cycle of least period $K$ in dimension $d+1$.
Consequently, in the coordinates of \cite{RZ},
\[
 \operatorname{int}\big(\Omega_{\cyc}^{(2r)}
 \setminus\Omega_{\cyc}^{(2r-1)}\big)\ne\varnothing
 \qquad(r=2,3).
\]
\end{theorem}

The high-dimensional open sets accumulate at the threshold. We do not assert that the threshold itself lies in their interior. The proof below is qualitative. Section~\ref{sec:direct} gives explicit bounds for the period-21 case.

\subsection{The two single-point certificates}
First exclude nonconstant $K$-periodic orbits in $\R^d$ at $P_K$.
This is a special case of \cite[Theorems 1.1 and 1.2]{RZ}. Here
are direct checks of precisely the cases we use. A return of a
pair after $K$ steps forces a periodic orbit by the recurrence.
A constant orbit for a centered objective must be zero.

For $K=21$ the convergence estimate on the outer box in
Section~\ref{sec:direct} suffices, since every convergent periodic
sequence is constant. For $K=10$ we can exclude ten-step returns of a
consecutive pair on any nonconstant trajectory throughout $2.616\le G\le2.6173$ at
the stated $b,m$. Multiply the objective by $G/2.6173$ and use
step $2.6173$. The resulting class has lower curvature bound
$1308/26173$ and gradient Lipschitz bound one. Shift a nonconstant
orbit so that $x_0\ne x_1$. Let $Y_a$ be the four combinations
of the ten positions specified by the rows of \fcode{RZTenExData}.
For each $a$ take $T=\ip{Y_a}{\sum_j\sigma_jY_j}$ with
$\sigma_a=1$ and $\sigma_j\in\{-1,1\}$ otherwise. The dependence
argument as in Section~\ref{sec:energy} makes at least one of the
32 tests $T$ nonpositive. For each test the table certifies
\[
 2\cdot10^{10}T-2\norm{x_0-x_1}^2+\sum_{i,j} w_{ij}E_{ij}
   =\sum_a d_a\norm{L_a x}^2 .
\]
In \eqref{edge} take $\Phi=Gf$ for the original objective,
$\ell_o=1308/10000$ and $U_o=26173/10000$. The two integer
filters compute $24865A$ and $24865B$, and the stored residual
is $E_{ij}=-24865^2D_{ij}\le0$. The $L_a$ are integer rows
and $w_{ij},d_a$ are nonnegative. The potential coefficients cancel. Thus every
test is strictly positive, a contradiction. This exclusion alone
says nothing about trajectories without a ten-step return.

Put $\theta_j=2\pi j/K$, $w_j=e^{\mathrm{i}\theta_j}$ for $j\in J$.
These are distinct $K$th roots of unity in the upper half-plane.
One is primitive since $\gcd(3,10)=\gcd(4,21)=1$. Following
\cite[Sections 4.1 and 5.1]{RZ}, choose positive mode energies $s_j$
and identify $\R^{d+1}$ with $\mathbb C^J$ as real inner product spaces.
The phases $Z_a=(\sqrt{s_j}\,w_j^a)_{j\in J}$ are pairwise distinct.
The needed inequalities on the energies are
\begin{equation}\label{folded}
 \sum_{j\in J}s_j\phi_{P_K}(\theta_j,l)\le0
 \qquad(1\le l<K),
\end{equation}
with the following normalization.

For $q=(G,b,m)$ define
\begin{align*}
 M_q(\theta)&=\frac{1+b-mG-be^{-\mathrm{i}\theta}-e^{\mathrm{i}\theta}}{(1-m)G},\\
 \phi_q(\theta,l)&=\operatorname{Re}\left[
   \overline{M_q(\theta)}(1-M_q(\theta))(e^{-\mathrm{i}l\theta}-1)\right].
\end{align*}
We use the factorization of \cite[Theorem 2.1 and Sections 4.2
and 5.2]{RZ}. Specifically, for fixed nonnegative weights
$\lambda_l$ on $\mathcal L$ and $u=\cos\theta$ we require
\begin{equation}\label{symbol}
 H_q(\theta):=\sum_{l\in\mathcal L}\lambda_l\phi_q(\theta,l),\qquad
 H_{P_K}(\theta)=(1-u)\prod_{j\in J}(u-\cos(2\pi j/K))^2 R(u)
\end{equation}
with $R$ strictly positive on $[-1,1]$. In the normalization of
\cite[Theorem 2.1]{RZ}, the lag polynomial is
$P_l(u)=\phi_q(\theta,l)/(1-u)$ for $u\ne1$. At $u=1$ both sides of
the factorization vanish. Normalize the exact multipliers to sum to
one as follows. Let $a_l$ be the solution with $a_1=1$ and $Q$
the quotient computed with those same coefficients. Set
$s=\sum_l a_l$, $\lambda_l=a_l/s$ and $R=Q/s$.
The exact contact and derivative equations give the double
zeros before interval bounds certify positivity of the quotient.
Keep the weights fixed as $q$ varies.

\lead{Reconstruction at period ten.}
Write $c=(\sqrt5-1)/4$ and $D=G(1-m)$. For this calculation let
$P_l^*=40000D^2P_l$ and reduce modulo $u^2-c^2$ to get
$E_l+uO_l$. The two nodes are $c,-c$. With
$\delta_{10}=E_1O_7-O_1E_7$ the exact identity is
\[
 A_4+\sqrt5 B_4=\tfrac{1-\sqrt5}{8}\delta_{10}.
\]
The conjugate factor $A_4-\sqrt5 B_4$ is strictly negative on
$[2.61,2.62]$. On the same interval $\delta_{10}$ is strictly
increasing and changes sign between
$26172341584470359/10^{16}$ and $26172341584470360/10^{16}$.
These checks in \fcode{RZTenRoot} and \fcode{RZTenIdentification}
also place the root inside the interval used for the exclusion.

At this root take the energies
\[
 s_2=\frac{cO_1-E_1}{1-c},\qquad
 s_3=\frac{cO_1+E_1}{1+c}.
\]
After multiplication by $40000D^2$, the left side of \eqref{folded}
is $2c(O_1E_l-E_1O_l)$. It vanishes for $l=1,7$.
The other seven values are strictly negative.
For the multipliers reduce the four signed polynomials modulo
$(u^2-c^2)^2$. At the nodes the rows $-9,-3,10$ agree with
$1,7,0$, respectively. Choose the combined coefficient of $1,-9$
and the coefficient of $-3$ proportional to $(E_7,-E_1)$.
This cancels the first remainder. The two coefficients of
$u^2-c^2$ and $u(u^2-c^2)$ then determine the split and the
coefficient of $10$. The file \fcode{RZTenData} clears the common
denominator by the corresponding minor. In this orientation the
four coefficients are positive. \fcode{RZTenFactor} verifies the
polynomial identity. Its degree-seven quotient has positive
Bernstein coefficients on each of $[-1,0]$ and $[0,1]$, as checked
in \fcode{RZTenSigns} and \fcode{RZTenBernstein}.

\lead{Reconstruction at period 21.}
Here use $P_l^*=D^2P_l$. Write $v_l$ for the three unscaled
$\phi$ values in frequency order. The mode energies are
$v_9\times v_1$. They are positive, and the third active equality
follows from the vanishing determinant. The files
\fcode{PhaseHarmonic} and \fcode{PhaseHarmonicLag} check the three
active and seventeen inactive inequalities. The identity in
\fcode{RZAuxThreshold} relates the determinant of the divided rows
to the trigonometric determinant by explicit column factors.

For the six coefficients set the coefficient of lag $1$ to one.
The two independent value equations and the three derivative
equations determine the remaining five. The third value equation
follows from the active determinant. The certificate verifies
all three double roots. After division the degree is at most 20.
In \fcode{PhaseBernstein} the degree-50 Bernstein coefficients of
this quotient are at least $1/5$. In both reconstructions the
quotient for the cleared rows must be divided by the sum of their
multipliers and by the row scale, $40000D^2$ or $D^2$ respectively,
to obtain the function $R$ of \eqref{symbol}.

To compare with a return after $K$ steps, divide $Z^K-1$ by
\[
 (Z-1)\prod_{j\in J}(Z-w_j)(Z-\overline{w_j}).
\]
The factors are distinct, so the quotient is a polynomial. On
$|Z|=1$ with $\operatorname{Re} Z=u$, the squared modulus of $Z-1$
is $2(1-u)$ and that of each conjugate pair is
$4(u-\operatorname{Re}w_j)^2$. Hence
$|Z^K-1|^2$ equals the contact factor in \eqref{symbol} times a
continuous nonnegative function of $u$. Evaluate the remaining
polynomial at $u+\mathrm{i}\sqrt{1-u^2}$, take the squared modulus and
multiply by $2\cdot4^{|J|}$. Its maximum is finite and positive.
Dividing the minimum of $R$ by this maximum gives $a>0$ below.
Joint continuity on a compact parameter neighborhood times the circle
gives the second assertion.
\begin{equation}\label{dom}
 H_{P_K}(\theta)\ge a|e^{\mathrm{i}K\theta}-1|^2,\qquad
 \xi(q):=\norm{H_q-H_{P_K}}_\infty\longrightarrow0\quad(q\to P_K).
\end{equation}

\subsection{Low-dimensional window obstruction}
Work in $\R^d$ for the chosen row, translate the minimizer to zero and set $f(0)=0$. There are a constant $c>0$ and a neighborhood of $P_K$ such that for all parameters there, every admissible segment $x_0,\ldots,x_{K+1}$ satisfying the recurrence at indices $1,\ldots,K$ obeys
\begin{equation}\label{local}
 \norm{x_K-x_0}^2+\norm{x_{K+1}-x_1}^2
 \ \ge\ c\sum_{i=0}^{K+1}\norm{x_i}^2 .
\end{equation}
Otherwise take $q_n\to P_K$ and nonzero segments whose return error
divided by the sum on the right tends to zero. Divide the positions
by $s=(\sum_{i=0}^{K+1}\norm{x_i}^2)^{1/2}$ and use
$s^{-2}f(s\,\cdot)$. This preserves the curvature bounds and the
recurrence. The positions now lie in a compact set.

For the objective and its gradient $g$, use the pointwise bounds
$0\le f(y)\le\norm{y}^2/2$ and $\norm{g(y)}\le\norm{y}$.
The product of these compact sets over all $y$ is compact.
The lower quadratic model and the gradient Lipschitz bound are closed
conditions at each fixed pair of points. They suffice to recover
$g=\nabla f$, since applying the lower model in both directions
bounds the linearization error by $\norm{x-y}^2$.
To pass the recurrence to a limit with moving positions, impose for
each fixed $y$ and each $1\le t\le K$ the closed inequality
\[
 \norm{(1+b)x_t-bx_{t-1}-x_{t+1}-Gg(y)}^2
 \le G^2\norm{x_t-y}^2 .
\]
This follows from the gradient Lipschitz bound. At a joint cluster
point, taking $y=x_t$ recovers the recurrence. Its final pair equals
its initial pair. The pointwise exclusion forces the entire segment
to be zero, contradicting normalization. This proves \eqref{local}.
For lower dimensions append zero coordinates and add
$\norm{y}^2/2$ on the complementary subspace.

\subsection{A segment estimate}
Take any $N\ge K+2$ consecutive positions of a true trajectory, relabeled $x_0,\ldots,x_{N-1}$. For the estimates in this subsection only, index arrays cyclically modulo $N$. Put $\|x\|_2^2=\sum_t\norm{x_t}^2$, $(D_Kx)_t=x_{t+K}-x_t$. Summing \eqref{local} over all windows wholly contained in the segment counts each position at least once and each difference at most twice. Hence
\begin{equation}\label{coerc}
 2\|D_Kx\|_2^2\ge c\|x\|_2^2.
\end{equation}
Let $g_t=\nabla f(x_t)$, $u_t=(g_t-mx_t)/(1-m)$ and $v_t=x_t-u_t$. By \eqref{edge} applied to $(f-m\norm{\cdot}^2/2)/(1-m)$, summing over each cyclic lag cancels the scalar potentials and gives
\[
 Q(g,x):=\sum_{l\in\mathcal L}\lambda_l\sum_t
       \ip{u_{t+l}}{v_t-v_{t+l}}\le0 .
\]
Indeed the inner sum is the negative of the sum of the gaps $D_{t,t+l}$ after reindexing the diagonal term. This use of cyclic labels is valid for the true samples even across
the cut. In fact every permutation gives a nonpositive sum. The formal
bound on the weighted mean uses the largest individual cut score.

Replace $g_t$ by $\widetilde g_t=((1+b)x_t-bx_{t-1}-x_{t+1})/G$, using cyclic neighbors. Only indices $0,N-1$ can change. With $B=\norm{x_0}^2+\norm{x_1}^2+\norm{x_{N-2}}^2+\norm{x_{N-1}}^2$ we have
\[
 \|\widetilde g-g\|_2\le C\sqrt B,\qquad
 \|g\|_2+\|\widetilde g\|_2\le C\|x\|_2 .
\]
Here and below $C$ may increase, uniformly on a small closed neighborhood inside the quadratic stability region. The bounds follow from the three-term formula, $G$ bounded away from zero and $\norm{g_t}\le\norm{x_t}$. The lag shifts are isometries and $1-m$ is bounded away from zero. Replacing the factors one at a time and using Cauchy--Schwarz gives
\begin{equation}\label{boundary}
 Q(\widetilde g,x)\le C\sqrt B\,\|x\|_2 .
\end{equation}

Use the unitary discrete Fourier transform with synthesis waves
$e^{\mathrm{i}t\theta_j}$, $\theta_j=2\pi j/N$. The transformed $u$
after replacement is $M_q(\theta_j)\widehat x_j$. To check the
conjugation convention, put $c_0=(1-m)G$, $Z=e^{\mathrm{i}\theta}$,
$T=c_0M_q(\theta)$. Then
\[
 \operatorname{Re}\!\left[Z^l T\,\overline{(1-Z^l)(c_0-T)}\right]
 = c_0^2\phi_q(\theta,l).
\]
This is \fcode{normalized\_lag}. Lean uses the unnormalized transform
with squared Fourier masses divided by $N$. By Parseval, \eqref{dom}
and \eqref{coerc},
\begin{align*}
 Q(\widetilde g,x)&=\sum_{j=0}^{N-1} H_q(\theta_j)\norm{\widehat x_j}^2\\
 &\ge a\|D_Kx\|_2^2-\xi(q)\|x\|_2^2
 \ \ge\ (ac/2-\xi(q))\|x\|_2^2.
\end{align*}
Shrink the neighborhood so that $\xi(q)<ac/4$. In particular an actual periodic orbit, repeated with $N\ge K+2$ an integer multiple of its period, has $\widetilde g=g$ when cut at a period boundary, hence must be zero. This already removes the period cutoff in the local exclusion. For a general segment, \eqref{boundary} gives $\|x\|_2^2\le C B$.

\subsection{Continuation to all trajectories}
The terminal state in the segment bound prevents us from immediately passing to the limit. We use a homotopy related to \cite[Lemma D.5]{PV} and \cite[proof of Theorem 3.4, p.~10]{PV2}. Relabel the trajectory so that $x_0,x_1$ here are the initial pair $x_{-1},x_0$ of \eqref{hb}. With $S_t=\norm{x_t}^2+\norm{x_{t+1}}^2$ the segment estimate yields
\begin{equation}\label{finite}
 \sum_{t=0}^n S_t\le A(S_0+S_n)\qquad(n\ge0)
\end{equation}
for one $A>1$. Indeed, on the segment of length $n+2$ the boundary
quantity is $S_0+S_n$ and each position enters at most twice on the
left. For the finitely many shorter lengths enlarge $A$ using the
uniform Lipschitz bound of the state update, which fixes zero.

Fix $q$ in a sufficiently small neighborhood and a centered $f$.
In both rows $a_0=(1+b)/G$ lies in $(m,1)$ at the threshold, and
this persists nearby. For $s\in[0,1]$ put
$f_s=(1-s)a_0\norm{\cdot}^2/2+s f$. All these objectives have the
same curvature bounds. The update $T_0$ on pairs satisfies
$T_0^2=-bI$, so some iterate contracts the state norm uniformly in
the initial pair.

Suppose an iterate of $T_s$ contracts all states by a common factor
below one. In \eqref{finite} send the terminal index to infinity
along multiples of that iterate. Nonnegativity gives
$\sum_{j=0}^n S_j\le A S_0$ for every finite $n$. Restarting at $t$
gives
\[
 W_{t,n}:=\sum_{j=t}^n S_j\le A S_t,\qquad
 W_{t+1,n}\le(1-1/A)W_{t,n},\qquad
 S_t\le A(1-1/A)^t S_0 .
\]
The resulting constants are independent of $s$ and of the initial
contraction factor.

Choose $p$ with $A(1-1/A)^p<1/4$. Each $T_s$ is uniformly
$B_0$-Lipschitz in the Euclidean state norm for some $B_0\ge1$,
and $\norm{T_s z-T_{s'}z}\le2G|s-s'|\norm{z}$.
The maps fix zero, so iteration gives
\[
 \norm{T_s^p z-T_{s'}^p z}\le 2Gp B_0^{p-1}|s-s'|\norm{z}.
\]
Choose a finite mesh from zero to one making the coefficient on
the right at most $1/4$ at successive mesh points. At the first
point the geometric bound gives a $p$-step contraction by $1/2$.
At the next point the comparison gives a contraction by $3/4$,
which recovers the geometric bound and hence the factor $1/2$.
Induction reaches $s=1$. In the original indexing the second term
of $S_t$ is $E_t$, proving the desired rate.

\subsection{High-dimensional cycles at nearby interior points}
Let $P_K=(\bar G,\bar b,\bar m)$ and retain the phases $Z_i$
specified above. Keep $b=\bar b$ and $m=\bar m$ for the moment.
Set
\[
 h_i=(1+b)Z_i-bZ_{i-1}-Z_{i+1},\quad
 g_i=h_i/G,\quad \Delta Z=Z_j-Z_i,\quad\Delta g=g_j-g_i .
\]
For equal function values the interpolation conditions of \cite[Theorem 4]{THG} are $I_{ij}\le0$, where
\[
 I_{ij}=-\ip{g_j}{\Delta Z}
 +\frac{\norm{\Delta g}^2+m\norm{\Delta Z}^2-2m\ip{\Delta g}{\Delta Z}}{2(1-m)}.
\]
To check feasibility at $P_K$, take $j=i+l$ with $1\le l<K$.
On the block of frequency $\theta$ the vector $g_i-mZ_i$ equals
$(1-m)M_q(\theta)Z_i$. Substitution and orthogonality of the
blocks give the identity obtained by combining \fcode{folded\_loss} with \fcode{normalized\_lag},
\[
 2(1-m)G^2 I_{i,i+l}
 = 2((1-m)G)^2\sum_{j\in J}s_j\phi_q(\theta_j,l).
\]
Thus \eqref{folded} supplies all the ordered-pair inequalities at
the threshold. For $i\ne j$ we have
\[
 \frac{\mathrm d}{\mathrm dG}(G I_{ij})
 =\frac{m\norm{\Delta Z}^2-\norm{h_j-h_i}^2/G^2}{2(1-m)} .
\]
On a mode of angle $\theta$ the map from $Z_i$ to $h_i$ multiplies squared lengths by
$(1+b)^2(1-\cos\theta)^2+(1-b)^2\sin^2\theta$.
Dividing by $G^2$ gives a factor greater than $(1-\cos\theta)^2/4$ whenever $G<2(1+b)$. For $K=10$ the cosines are below $1/2$, giving a lower bound $1/16>1/20$. For $K=21$ they are at most $\cos(2\pi/7)<\cos(\pi/4)<3/4$, giving $1/64>0.00937>\kappa_{21}$. Orthogonality now makes the derivative strictly negative for every distinct pair.

It follows that all off-diagonal inequalities are strict for $G$
just above $\bar G$. They persist in an open neighborhood in all
three parameters, using the same positions and equal values and
recomputing $g_i$ from the recurrence.

For completeness, the finite interpolation step has a direct proof.
Choose the common objective value zero. Put
$A_i=(g_i-mZ_i)/(1-m)$ and
\[
 p_i=\ip{Z_i}{A_i}-\tfrac12\norm{A_i}^2+
       \frac{m}{2(1-m)}\norm{Z_i}^2 .
\]
The conditions $I_{ij}\le0$ give
$p_j-p_i+\ip{Z_i-A_i}{A_i-A_j}\ge0$ by expansion.
Maximize $\ip{x}{u}-\norm{u}^2/2-p$ over the convex hull of
$(A_i,p_i)$ and call the value $H(x)$. The same segment argument
as in \eqref{dual} shows that $\nabla H$ is nonexpansive and that
$(A_i,p_i)$ maximizes the expression at $Z_i$. Consequently
$m\norm{x}^2/2+(1-m)H(x)$ realizes the required gradients.
Substitution of the maximizing vertex gives
$H(Z_i)=-m\norm{Z_i}^2/(2(1-m))$, so the objective vanishes at
every sample. In Lean, \fcode{Lift.interpolate\_zero} includes the
sample values as well as the curvature and gradient conclusions.
Intersecting the open set of cycles with the low-dimensional
neighborhood proves Theorem~\ref{transfer}.\hfill\qedsymbol

\lead{Scope of the formal transfer.}
The structure \fcode{HB.SpectralGap.Cited} packages the exclusion,
the modes, \eqref{folded} and \eqref{symbol}. The proofs
\fcode{Ten.verified} and \fcode{Period21.explicit\_certificate},
together with the period-ten exclusion, supply the data used by
the two instances. They establish the required special cases,
without checking the broader claims of \cite{RZ}.
Lean derives the return quotient, compactness, segment estimate,
continuation and cycle realization. Its \fcode{Neighborhoods}
conclusion uses one pair of rate constants across all lower
dimensions and places each sufficiently small right shift in
the interior of the simultaneous region. The theorem
\fcode{interior\_diff} excludes nonconstant lower-dimensional cycles
of every period and permutes the parameters back to $(m,b,G)$.

\subsection{An explicit certificate for the five-versus-six gap}\label{sec:direct}
We now prove the second row of Theorem~\ref{main} directly. The energy argument below uses neither the spectral estimate \eqref{dom} nor continuation. It bounds every trajectory in dimensions at most five on a box larger than $\B_6$. We give two six-dimensional constructions inside that box. Integer phase points work on the three rational boxes in \eqref{smallbox}. An algebraic orbit works up to the known threshold and gives a segment of interior points.

The three frequencies $3/21,4/21,5/21$ and lag pairs reducing to
$1,9,17$ modulo 21 were identified in
\cite[Theorem 3.17, Table 2 and Appendix G.4]{PV}. Ren and Zheng
\cite[Theorem 1.2 and Section 5.1]{RZ} proved dimension rigidity at
the threshold. In the proof below, only the algebraic construction
and its identification with this threshold use the three frequencies
explicitly. The convergence estimate and the rational boxes can be
checked separately.

\begin{theorem}[Uniform estimate and one-sided accumulation]\label{direct}
With the notation of \eqref{smallbox}, let $\mathcal O$ be the closed box
\[
 \begin{aligned}
  |G-G_*|&\le 2\cdot 10^{-12},\qquad |b-b_*|\le 2\cdot 10^{-12},\\
  9362812664&\le 10^{12}m\le 9362812668 .
 \end{aligned}
\]
For every $q\in\mathcal O$, every admissible objective in dimension $d\le5$ and every initial pair, the squared errors satisfy
\begin{equation}\label{rate5}
 E_k\le \left(1-\frac{1}{2\cdot10^{12}}\right)^{k+1}
 (2\cdot10^6\cdot28\cdot4^{28})(E_{-1}+E_0),\qquad k\ge-1 .
\end{equation}
We have $\B_6\subset\mathcal O$, and every $q\in\B_6$ admits a six-dimensional orbit of least period 21 with the same list of phase positions.

There is a unique pair $(u,m_*)$ satisfying \eqref{root21} and \eqref{active21}. The closed ball of radius $10^{-12}$ about $P_{21}=(G_*,b_*,m_*)$ lies in $\mathcal O$. At $P_{21}$ there is a six-dimensional orbit of least period 21. Every point $P_{21}+(h,0,0)$ with $0<h<10^{-12}$ is interior to the region where \eqref{rate5} holds and some six-dimensional orbit has least period 21.
\end{theorem}

\lead{One energy and sixty branches.}
Center the iterates at the minimizer and use \eqref{edge} with
\[
 (\ell_o,U_o)=10^{-12}(20979956546,2240775000002),\qquad
 D=10^{12}(U_o-\ell_o)=2219795043456.
\]
On $\mathcal O$ we have $\ell_o\le Gm$ and $G\le U_o$. At time $k\ge-1$ put $z_i=x_{k+i}$ for $0\le i\le27$. The graph of directed inequalities has vertices $1,\ldots,26$ and the minimizer $*$, encoded as vertex zero in the files. The window position $z_0$ plays no role as a vertex. Using the integer tables in \fcode{certificates/box5/}, define
\[
 \begin{aligned}
 V_k/D^2&=\sum_{i,j=0}^{26}P_{ij}\ip{z_i}{z_j}
   +\sum_{i=1}^{25}(u_iD_{i*}+v_iD_{*i}),\\
 S_k&=D^2\sum_{i=0}^{27} E_{k+i}.
 \end{aligned}
\]
The files \fcode{storage.csv} and \fcode{potential.csv} give $P$ and the pairs $(u_i,v_i)$. Apply the six rows of \fcode{projection.csv} to $(z_1,\ldots,z_{26})$ to obtain $Y_0,\ldots,Y_5$. Take a nonzero dependence of these vectors. Divide by a coefficient of largest absolute value, at index $a$, and pair with $Y_a$ to obtain
\[
 \norm{Y_a}^2\le\sum_{j\ne a}|\ip{Y_a}{Y_j}|.
\]
Choose $j\ne a$ maximizing the absolute inner product and $\sigma\in\{-1,1\}$ making $\sigma\ip{Y_a}{Y_j}\le0$. Then $T_{aj\sigma}=\ip{Y_a}{Y_a+5\sigma Y_j}\le0$, including when $Y_a=0$. This single choice applies to all coordinates.

For each of the $6\cdot5\cdot2$ choices, the corresponding row of \fcode{multipliers.csv} supplies nonnegative edge weights $w$ with
\begin{equation}\label{decr5}
 V_k-V_{k+1}-10^4 S_k-D^2\sum_{i\ne l}w_{il}D_{il}+D^2T_{aj\sigma}\ge0 .
\end{equation}
Here the $Y_j$ use the integer rows directly. The column $c=20000^2$ in the multiplier table cancels the two factors of $1/20000$ in the normalized test, since
\[
 c\left\langle\frac{Y_a}{20000},\frac{Y_a+5\sigma Y_j}{20000}\right\rangle=T_{aj\sigma}.
\]
The other two bounds are
\begin{equation}\label{energy5}
 10^{10}D^2 E_k\le V_k\le 2\cdot10^{16} S_k .
\end{equation}
For the lower bound discard the nonnegative anchor terms and check $P-10^{10}I\succ0$. For the upper bound first increase all anchor weights to $2\cdot10^{16}$, so \eqref{anchor} removes the scalar potentials. For \eqref{decr5} the incoming and outgoing sums cancel these potentials as in Section~\ref{sec:check}, now with $\Delta_0=\Delta_{26}=0$.

To verify the resulting quadratic forms put $t=5\cdot10^{11}(b-b_*)\in[-1,1]$ and substitute
\[
 DA_i=(-615200000000-2t)z_{i-1}
       +(1594220043454+2t)z_i-10^{12}z_{i+1}.
\]
Use the Bernstein coordinate $\lambda=(1+t)/2$ in \eqref{bern}. If $M_-,M_c,M_+$ are the residual matrices at $t=-1,0,1$, respectively, check the three coefficients $M_-,4M_c-M_--M_+,M_+$. For each bound and each branch Lean verifies three integer sums of squares after multiplying the forms by two. This gives $3(60+2)=186$ identities. Independent elimination in \fcode{audit\_five\_six.py} uses just one copy of the constant lower bound on 27 coordinates. The 180 decrease matrices and three upper bound matrices each have order 28, for $27+183\cdot28=5151$ strictly positive pivots in total.

Selecting the nonpositive test in \eqref{decr5} at each step and using \eqref{edge} and \eqref{energy5} gives
\[
 V_{k+1}\le V_k-10^4 S_k\le\left(1-\frac{1}{2\cdot10^{12}}\right)V_k.
\]
The growth estimate of Section~\ref{sec:lower} applies on $\mathcal O$, since $0<G<2(1+b)$, $1+b\le5/3$ and $b^2\le2/5$. Thus
\[
 V_{-1}\le2\cdot10^{16}D^2\cdot28\cdot4^{28}(E_{-1}+E_0).
\]
Iterating the decrease $k+1$ times and dividing by $10^{10}D^2$ proves \eqref{rate5} without any a priori bound on the trajectory.

\lead{Three rational boxes with a common list of phases.}
The parameters in \eqref{smallbox} satisfy
\[
 6000\le10^{16}(G-G_*)\le14000,\qquad
 10^{16}|b-b_*|\le4000.
\]
The allowed range of $10^{16}(m-m_c)$ on $\mathcal O$ is $[-17540,22460]$. Table~\ref{tab:radius} shows that each of the three boxes fits inside $\mathcal O$ and that the shifted box is disjoint from the two concentric boxes.

Use the 21 integer positions $Z_i\in\R^6$ from \fcode{SixCycleData}, numbered from zero with indices read modulo 21. For each $j\in\{1,500,4000\}$ recompute the inner bounds
\begin{equation}\label{inner6}
 \ell_j=(G_c+r_j)(m_j+r_j),\qquad U_j=G_c-r_j .
\end{equation}
Then $Gm\le\ell_j<U_j\le G$ on $\B_{6,j}$. For that box define
\[
 H_i(b)=(1+b)Z_i-bZ_{i-1}-Z_{i+1},\qquad
 a_i=\frac{H_i(b)-\ell_j Z_i}{U_j-\ell_j}.
\]
At $b=b_*+r_j t$ put
\[
 Q_{il}(t)=\ip{Z_i-a_i}{a_i-a_l}=c_0+c_1t+c_2t^2,\qquad
 \sigma_j=10^{-32}\min_{i\ne l}(c_0-|c_1|-|c_2|).
\]
The coefficients depend on the box and the ordered pair. Use $c_0=Q_{il}(0)$, $2c_1=Q_{il}(1)-Q_{il}(-1)$ and $2c_2=Q_{il}(1)+Q_{il}(-1)-2c_0$. The factor $10^{-32}$ reports the same bound one would obtain after dividing all positions by $10^{16}$.

\begin{table}[htbp]
\centering\small
\caption{Rational boxes with separate bounds \eqref{inner6}. The last columns give a minimizing ordered pair and a strict enclosure of the normalized bound.}\label{tab:radius}
\smallskip
\begin{tabular}{@{}rrrrrr@{}}
\hline
$j$ & $m_j-m_c$ & $r_j$ & $10^{16}(m-m_c)$ & $(i,l)$ & $10^{15}\sigma_j$\\
\hline
$1$ & $0$ & $10^{-16}$ & $[-1,1]$ & $(1,18)$ & $(24,25)$\\
$500$ & $0$ & $5\cdot10^{-14}$ & $[-500,500]$ & $(1,18)$ & $(4,5)$\\
$4000$ & $-10^{-12}$ & $4\cdot10^{-13}$ & $[-14000,-6000]$ & $(7,8)$ & $(5,6)$\\
\hline
\end{tabular}
\end{table}

Table~\ref{tab:radius} summarizes the $21\cdot20=420$ ordered tests per box, 1260 in all. Every $Q_{il}$ with $i\ne l$ is positive throughout $|t|\le1$. Hence $a_i$ is the projection of $Z_i$ onto the convex hull of the $a_l$. Use this hull and $(\ell_j,U_j)$ in \eqref{proj} to obtain $\nabla\Phi(Z_i)=H_i(b)$. The function $f=\Phi/G$ is admissible at $L=1$ and realizes the cycle from $(Z_0,Z_1)$. The 21 positions are pairwise distinct, as direct comparison of the integer rows confirms. This proves least period 21. The objective may depend on the box and the parameter triple. Scaling to $Lf$ gives the second row of Theorem~\ref{main} for arbitrary $L>0$.
The declaration \fcode{HB.SixCycle.rescaled\_common} uses the single
list of phases on $\B_{6,500}\cup\B_{6,4000}=\B_6$ with this scaling.

\lead{An algebraic threshold.}
Use the polynomial and intervals
\begin{equation}\label{root21}
\begin{aligned}
 p(u)&=u^6-u^5-6u^4+6u^3+8u^2-8u+1=0,\\
 B&=1911145611572281465622668107534933332,\qquad B\le 10^{36}u\le B+1,\\
 9362812665753898&<10^{18}m_*<9362812665753899 .
\end{aligned}
\end{equation}
Write $R$ for the rotation with first column
$(u,\sqrt{4-u^2})/2$. In the three blocks take
$Z_i^{(k)}=R^{ki}(2,0)$, $k=3,4,5$. To identify the angle, put
$\theta=2\pi/21$. The identity $\cos(7\theta)=-1/2$ and the
multiple-angle formulas give
$(2\cos\theta+1)p(2\cos\theta)=0$. Since
$2\cos\theta>2\cos(\pi/8)>9/5$ and $p(9/5+y)$ has strictly
positive coefficients in positive degrees, this root is the unique
one above $9/5$. The endpoint signs below therefore identify
$u=2\cos\theta$.
In real coordinates write $R^n(2,0)=(c_n,\sqrt{4-u^2}s_n)$.
Both sequences obey $v_{n+2}=uv_{n+1}-v_n$ with initial pairs
$(2,u)$ and $(0,1)$ respectively. Their polynomial representatives
modulo $p$ repeat after 21 steps. The file \fcode{SixTrig} checks the
single-step rotation on the full table and identifies the complex
form of every block as $2\exp(\mathrm{i}\theta_k i)$ with $\theta_k=2\pi k/21$.

For any list of phases put $H_i=H_i(b_*)$ and
\[
 S_{ij}(G,m)=\ip{G Z_i-H_i}{(H_i-GmZ_i)-(H_j-GmZ_j)} .
\]
Let $\mathbf r_l(m)$ have three entries, obtained by evaluating $40000^2 S_{0l}(G_*,m)$ on the individual blocks in order. With $w(m)=\mathbf r_9(m)\times \mathbf r_1(m)$, the final equation defining a certified pair is
\begin{equation}\label{active21}
 F(u,m_*)=\mathbf r_{17}(m_*)\cdot w(m_*)=0 .
\end{equation}
The lag $17$ is $-4$ modulo 21. By rotational symmetry it suffices to check one starting phase for each lag. The rows are affine in $m$ with coefficients polynomial in $u$ after reduction by $p$. The cross product enforces the two equalities for lags 9 and 1. Its order is chosen so that the three weights are positive.

The endpoint signs of $p$ in \eqref{root21} are $-,+$. On the larger interval $[a,b']=[1.91,1.92]$ we have
\[
 p'(u)\ge6a^5+18a^2+16a-5(b')^4-24(b')^3-8>2.
\]
Thus the stated enclosure for $u$ contains exactly one root. For this root $F$ has signs $+,-$ at the lower and upper $m$ endpoints. A second application of the intermediate value theorem gives a certified pair.

The files \fcode{SixCycleRing}, \fcode{SixCycleSigns} and \fcode{SixCycleRoots} give the sign checks needed for feasibility. The declarations \fcode{strict\_count} and \fcode{shifted\_strict\_count} in \fcode{RZAuxSupports} give the exact counts. The separate script \fcode{certificates/review\_threshold.py} recomputes the signs. On the enclosing intervals all three components of $w$ are positive. At $G_*$ the weighted supports for the 17 remaining nonzero lags have strictly positive lower bounds. At $G_*+10^{-3}$ all 20 nonzero lags have strictly positive lower bounds for the same weights. The reduced weight, support and determinant polynomials have degree at most five in $u$ and at most three in $m$. The sign bounds use interval arithmetic with integer endpoints.

Concatenate the three blocks multiplied by $\sqrt{w_k(m_*)}$, indexing the components of $w$ by $k=3,4,5$. Mode 4 alone distinguishes every pair of phases since $\gcd(4,21)=1$ and $w_4>0$. The resulting $Z_i$ have equal norm, so $\ip{Z_i}{Z_i-Z_j}=\norm{Z_i-Z_j}^2/2>0$ for $i\ne j$. The supports are nonnegative at $G_*$ and strictly positive off the diagonal at $G_*+10^{-3}$. At fixed $m=m_*$ their quadratic dependence on $G$ gives, for $d=10^{-3}$,
\[
 \begin{aligned}
 S_{ij}(G_*+h,m_*)={}&(1-h/d)S_{ij}(G_*,m_*)+(h/d)S_{ij}(G_*+d,m_*)\\
 &+h(d-h)m_*\ip{Z_i}{Z_i-Z_j}.
 \end{aligned}
\]
The projection construction with $(\ell,U)=(Gm,G)$ realizes the cycle at the threshold, since $S_{ij}$ is the support test multiplied by $(G-Gm)^2$. For $0<h<10^{-3}$ all off-diagonal tests are strict and persist in an open neighborhood in $(G,b,m)$, recomputing $H_i(b)$. To obtain both conclusions, observe that \eqref{root21} puts the entire closed ball of radius $10^{-12}$ about $P_{21}$ inside $\mathcal O$. Thus for $0<h<10^{-12}$ the shifted point is also interior to the region of five-dimensional convergence.

\lead{Identification of the threshold.}
For $\theta_k=2\pi k/21$, identify each plane with $\mathbb C$. The recurrence gives $H_i-G_*mZ_i=G_*(1-m)M_q(\theta_k)Z_i$ at $q=(G_*,b_*,m)$. Taking the real inner product and using $\norm{Z_i}^2=4$ in a single block yields
\[
 (\mathbf r_l(m))_k=-4\cdot40000^2 G_*^2(1-m)^2\phi_q(\theta_k,l).
\]
Let $M_3(m)=(\phi_q(\theta_k,l))_{l,k}$, with rows ordered
$(1,9,-4)$ and columns $(3,4,5)$ as in \cite[Section 5.1]{RZ}. Put
$C=4\cdot40000^2G_*^2(1-m)^2$. Reducing $-4$ modulo 21 and
reversing the three rows gives the order $(17,9,1)$ of the scalar
triple product in \eqref{active21}. Row reversal contributes a factor
$-1$ and the three row scalings contribute $(-C)^3$. Thus
\[
 F(u,m)=C^3\det M_3(m).
\]
The factor is positive on $[0,1/100]$.

Fix this $u$ and write $F(u,m)=\sum_{j=0}^3 a_jm^j$. The bounds in \fcode{SixCycleUnique} give $a_1\le-8\cdot10^{29}$, $a_2\le5\cdot10^{30}$ and $a_3\le0$. Hence on $0\le m\le1/100$,
\[
 \partial_m F(u,m)=a_1+2ma_2+3m^2a_3\le-8\cdot10^{29}+10^{29}<0.
\]
Uniqueness on this interval, which contains $[0.00936,0.00937]$, identifies the enclosed pair with the threshold of \cite{RZ} and completes the proof of Theorem~\ref{direct}.\hfill\qedsymbol

The files \fcode{SixSymbol} and \fcode{SixIdentification}
prove the row and determinant identities for $m<1$ and
uniqueness on $[0,1/100]$. The identification with the notation
of \cite{RZ} is a comparison of definitions.

\lead{Where the segment meets the rational boxes.}
By \eqref{root21}, $-1.02<10^{16}(m_*-m_c)<-1.01$. For
$0<h<10^{-12}$ the line $P_{21}+(h,0,0)$ misses $\B_{6,1}$ and
$\B_{6,4000}$ and meets $\B_{6,500}$ precisely when
$0.95\cdot10^{-12}\le h<10^{-12}$.
Both constructions work there, each with its own objective.
No box contains $P_{21}$. See \fcode{HB.Five.Position.segment\_overlap}.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1.8pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\raggedright
\bibitem{HA} Abdulaziz (AbdulazizHGA).
\emph{hb1d-cycles}. Version 0.2.0, 24 October 2026.
\href{https://github.com/AbdulazizHGA/hb1d-cycles/blob/0cfc2ba80119c15303d935ab65a88e9f1bd2d329/README.md}{Computational report and certificates}.
\bibitem{FHDA} K. Fotopoulos, M. Helcig, K. Deck and J. Alsbach.
\emph{Non-Acceleration of the Heavy-Ball Method in 1D}. 2026.
\arx{2610.25104}.
\href{https://github.com/kostfoto/Non-Acceleration-Heavy-Ball-1D/tree/bd1a2af99414e1de415ae2142c84b1dfbd20ba9d}{Companion Lean repository}.
\bibitem{GDT} B. Goujaud, A. Dieuleveut and A. Taylor.
\emph{Counter-examples in first-order optimization: a constructive approach}. 2023.
\arx{2303.10503}.
\bibitem{GTD} B. Goujaud, A. Taylor and A. Dieuleveut.
\emph{Provable non-accelerations of the heavy-ball method}.
\arx{2307.11291}.
\bibitem{riddles} B. Goujaud, A. Taylor and A. Dieuleveut.
\emph{Open Problem: Two Riddles in Heavy-Ball Dynamics}. 2025.
\arx{2502.19916}.
\bibitem{Hernanz} M. Hernanz.
\emph{The Optimal Rate Constant of Heavy-Ball Momentum on Smooth
Strongly Convex Functions}. 2026. \arx{2611.12310v2}.
\bibitem{LRP} L. Lessard, B. Recht and A. Packard.
\emph{Analysis and Design of Optimization Algorithms via Integral Quadratic Constraints}.
SIAM Journal on Optimization, 2016.
\href{https://doi.org/10.1137/15M1009597}{doi:10.1137/15M1009597}.
\bibitem{Liu} K. Liu, Q. Wu, Z. Sun, M. Chen, S. Li and B. Qu.
\emph{Sharp Initialization Guarantees for the Heavy-Ball Method}. 2026.
\arx{2610.10369}.
\bibitem{Ma} P. Ma.
\emph{A Cantor Family of Critical Heavy-Ball Tunings: Spectral Rigidity
and the Quintic Dimension Law}. Lean verification archive v3.2.1, 2026.
\href{https://github.com/peiyuan0320-sys/cantor-critical-heavy-ball-lean/blob/c25259bc40cc0eb295cdc421a1d69713153b5358/README.md}{Versioned description and scope}.
\bibitem{Orvieto} A. Orvieto.
\emph{Heavy-ball acceleration beyond quadratics via Verlet energies}.
2026. \arx{2612.10227v1}.
\bibitem{PACE} PACE project.
\emph{Heavy-Ball convergence beyond a two-point Lyapunov certificate}.
\href{https://github.com/optpku/PACE/blob/b283ef079708885200cc8d4d6543649947d5c24c/docs/results/heavy-ball-dynamics.md}{Project note, revision b283ef0}, 2026.
\bibitem{PV} D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}.
\emph{Two Answers on Heavy-Ball Dynamics}. 2026.
\arx{2610.09912v2}.
\bibitem{PV2} D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}.
\emph{Optimal supports in infinite zero-sum games and the convergence threshold of the heavy-ball method}. 2026.
\href{https://hexagonmath.org/2612.02915v1}{Hexagon 2612.02915v1}.
\bibitem{PVD} D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}.
\emph{Exact (Non-)Accelerations of Heavy-Ball Discretizations}. 2026.
\arx{2611.13584v1}.
\bibitem{polyak} B. T. Polyak.
\emph{Some methods of speeding up the convergence of iteration methods}.
USSR Computational Mathematics and Mathematical Physics, 4(5), 1--17, 1964.
\bibitem{RZ} F. Ren and S. Zheng.
\emph{Dimension Rigidity of Polyak Heavy-Ball Cycling: Sharp 3D/4D and 5D/6D Separations}.
15 December 2026. \href{https://doi.org/10.5281/zenodo.25223188}{doi:10.5281/zenodo.25223188}.
\href{https://github.com/nut109/heavy-ball-cycling-dimension-rigidity/blob/3b1d39aa04af14843d7cf48ae7ab2df7d5751bc9/paper/main.tex\#L556}{Source, question (i)}.
\bibitem{THG} A. B. Taylor, J. M. Hendrickx and F. Glineur.
\emph{Smooth Strongly Convex Interpolation and Exact Worst-case Performance of First-order Methods}.
Mathematical Programming, 2017.
\href{https://doi.org/10.1007/s10107-016-1009-3}{doi:10.1007/s10107-016-1009-3}.
\bibitem{VL} B. Van Scoy and L. Lessard.
\emph{Absolute Stability via Lifting and Interpolation}. 2022.
\arx{2209.06412}.
\end{thebibliography}
\endgroup
\end{document}